\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs,geometry,xcolor,fancyhdr,hyperref}
\definecolor{ink}{HTML}{172B38}
\definecolor{link}{HTML}{026B68}
\definecolor{grey}{HTML}{50646F}
\definecolor{rulecol}{HTML}{A7C0C0}
\hypersetup{pdftitle={A lower bound of 2.3 for unrestricted barriers of the unit square},pdfauthor={Youcheng Wang},colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksopen=false}
\hypersetup{pdfkeywords={opaque sets, unrestricted barriers, unit square, computer-assisted proof, geometric inequalities}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .4pt\hfill}}

\renewcommand{\arraystretch}{1.14}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\RR}{\mathbb R}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\LL}{\mathcal L^1}
\newcommand{\GG}{\mathcal G}
\newcommand{\FF}{\mathcal F}
\newcommand{\BB}{\mathcal B}

\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\cof}{\operatorname{cof}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\osc}{\operatorname{osc}}

\newcommand{\one}{\mathbf 1}
\newcommand{\ep}{\varepsilon}
\newcommand{\hb}{\widehat\beta}
\newcommand{\ov}{\overline}
\newcommand{\code}[1]{\textnormal{\ttfamily\small\detokenize{#1}}}
\newcommand{\key}[1]{\par\noindent\textit{#1.}\enspace}

\newcommand{\ddt}{\,\mathrm dt}
\newcommand{\dds}{\,\mathrm ds}
\begin{document}
\color{ink}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt}
\pdfbookmark[1]{Abstract}{abstract}
\begin{center}
{\LARGE\bfseries A lower bound of 2.3 for unrestricted\\[4pt] barriers of the unit square\par}
\medskip
{\large Youcheng Wang\par}
\smallskip
{\small\sffamily\color{grey}27 December 2026}
\end{center}
\begin{abstract}
Let $Q$ be the closed unit square. A barrier for $Q$ is a subset of the plane meeting every line that meets $Q$. We give a computer-assisted proof that the infimum of the one-dimensional Hausdorff outer measures of all such barriers is strictly greater than $2.3$. We impose no restriction on the location, boundedness or number of components of the barrier. We approximate barriers by finite segment lists and assign a matrix of marked intersections to each line. An obstacle inequality controls the integral of its determinant. Projection tests give a complementary bound involving two independently sampled points. We compare the bounds on a bounded mesh and on unbounded regions. The exceptional pairs of mesh cells form a bipartite graph. Independence then bounds the expected error by half the largest charge, which gives the strict inequality.
\end{abstract}

\section{Introduction}
Let $Q=[-1/2,1/2]^2$. We use the normalization of one-dimensional Hausdorff outer measure $\HH$ for which a line segment has its Euclidean length. Write
\[
  \BB=\{B\subseteq\RR^2:\ \ell\cap Q\ne\varnothing
             \ \Longrightarrow\ \ell\cap B\ne\varnothing
                     \text{ for every line }\ell\},\qquad
  L_Q=\inf_{B\in\BB}\HH(B).
\]
\begin{theorem}\label{thm:main}
$L_Q>23/10=2.3$.
\end{theorem}

In particular, the conclusion applies to a finite or countable family of rectifiable curves with length measured by the sum of their total variations. Indeed the outer measure of their union is at most that sum. We do not assume the existence of a minimizer.

Jones's projection argument \cite{jones}, combined with Lemma~\ref{lem:approx} below, gives $L_Q\ge 2$. For comparison, a barrier of length $\sqrt{2}+\sqrt{6}/2=2.638958\ldots$ consists of a Steiner tree on three corners and the segment from the fourth corner to the centre \cite{dj}. The two convex hulls meet at the centre. Thus the projections of the two connected pieces overlap or touch, and together they span the square in every direction.

For quantitative lower bounds see \cite{dj,kmop,kp}. Steinerberger \cite{st} studied stability in Jones's inequality. Tanaka \cite{tanaka} formalized bounds for barriers made of countably many rectifiable curves in Lean. For arbitrary subsets of the plane, Kiderlen \cite{kid} obtains $2.042$ and Choi \cite{choi} gives $2.1$. We use Kiderlen's approximation lemma and Choi's idea of allowing the multipliers in projection tests to depend on a second point.

\subsection{What changes when a barrier can leave the square}
An earlier preprint \cite{wang} concerned barriers contained in $Q$. We use the marked second moments, determinant identity and obstacle method developed there. We give the argument needed here in full. Containment had two important consequences. No line missing $Q$ could carry an intersection, and every point of a segment lay in a fixed compact region. Both simplifications disappear for unrestricted barriers.

In the present proof every intersection outside the target interval contributes to excess multiplicity. The coefficients in the line estimate distinguish these intersections. We use a price for each of 32 tangent directions, bound the loss from splitting a displacement by its exact price deficit, and treat unbounded positions by a finite collection of projection inequalities. The numerical data and the verification for the resulting whole-plane problem are separate from those in \cite{wang}.

\subsection{Plan of the proof}
Under the contrary assumption, finite lists of total length $T=23/10$ miss a uniformly vanishing amount of every target projection. Replace each segment by a fine path in two adjacent tangent directions. Write $mT$ for the price of a list, $\xi=1/m-1$ and $A_*=16027/10000$. The price is at most the length. We compare two estimates for one residual $R^+$ evaluated on two independent samples from the list. The required comparison is
\[
  2A_*\xi-o(1)\ \le\ \E R^+\ \le\
       2A_*\xi+\frac{e-192}{2^{20}}+o(1).
\]
The left inequality follows from the covering condition and the contact estimate. The right inequality is a local bound for pairs of positions and tangent mixtures, followed by an average. The terms involving the price deficit cancel. In Section~\ref{sec:end}, the graph of the exceptional pairs gives $e\le180$. The negative gap rules out the entire approximating sequence.

All directions of the lines to be intercepted remain continuous throughout. Only the tangents of the replacing paths lie in a finite set. The certificate is checked by integer and rational comparisons and by outward enclosures. Section~\ref{sec:check} describes the files, checks and limitations.

\section{Approximating lists and the cost of a displacement}\label{sec:reduction}

For $t\in\RR$, put $n_t=(\cos t,\sin t)$, $I_t=n_t\cdot Q$ and
$w_Q(t)=|I_t|=|\cos t|+|\sin t|$. A set $B$ is a barrier precisely when $I_t\subseteq n_t\cdot B$ for all $t$. For a finite list $\FF$ of closed segments write $\ell(\FF)$ for its total length, counting repetitions. Let
\[
  \delta_t(\FF)=\LL\left(I_t\setminus\bigcup_{D\in\FF}n_t\cdot D\right),
  \qquad \delta(\FF)=\sup_{0\le t<\pi}\delta_t(\FF).
\]
Only the union of the projections matters in the definition of the deficit.

\begin{lemma}[Kiderlen {\cite[Lemma 2]{kid}}]\label{lem:approx}
For every $B\in\BB$ of finite length and $\ep>0$ there is one finite segment list satisfying
\begin{equation}\label{eq:approx}
       \ell(\FF)\le\HH(B)+\ep,\qquad \delta(\FF)<\ep .
\end{equation}
\end{lemma}
\begin{proof}
We include the reduction because the conclusion is uniform in direction. Pass to a Borel hull of $B$ with the same measure. Decompose it into a countably rectifiable part $E$ and a purely unrectifiable remainder. By the Besicovitch--Federer projection theorem the remainder projects to a null set for almost every direction \cite{mattila}. For almost every $t$ the projection of $E$ therefore covers almost all of $I_t$.

Up to a null set, $E$ is covered by countably many compact regular injective $C^1$ arcs. Assign each point to its first covering arc. In arc-length parametrizations the total length of the assigned parameter sets is at most $\HH(B)$ by the area formula \cite{fed}. Cover these sets by countably many closed subintervals of total length less than $\HH(B)+\ep/2$ and discard a tail of total length less than $\ep/3$.

Replace each retained subarc by an inscribed polygonal path, making the sum of the Hausdorff distances less than $\ep/6$. Both projections are intervals. Each endpoint moves by at most the corresponding Hausdorff distance, uniformly in $t$. Thus the finite list of edges has the required length and misses at most $2\ep/3$ for almost every $t$. The endpoints of each projected segment vary continuously. The measure of the symmetric difference of two intervals is at most the sum of the endpoint displacements. Taking the finite union shows that $\delta_t$ is continuous, so the bound holds for every $t$.
\end{proof}

Assume for a contradiction that $L_Q\le T=23/10$. By \eqref{eq:approx} there is a sequence of lists with $\ell(\FF)\le T+o(1)$ and $\delta(\FF)=o(1)$. Trim at most $o(1)$ in length, or add segments if necessary, to have $\ell(\FF)=T$ exactly. Removing length $d$ increases any projection deficit by at most $d$.

For each list make an arbitrarily small common translation so that no segment lies on a line supporting any of the finitely many spatial boundaries used below. These include the edges of the symmetry regions, the mesh, and the finite subdivisions used outside it. For each segment and boundary the forbidden translations lie in at most a line. A translation of norm $d$ alters the deficit by at most $2d$, by translating the target interval back. Choose $d\to0$. No common bound on the positions of the lists is needed.

\subsection{Excess multiplicity}
Parametrize every segment at constant nonzero velocity $D_X$ with parameter measure $\dd\mu_X$. A state $X$ includes the segment index and the position on that segment. Let $N(t,s)$ count the intersections with $n_t\cdot X=s$, with multiplicity. Values corresponding to endpoints or entire collinear segments can be ignored in integration. The change to the projected coordinate gives
\[
 \int_\RR N(t,s)\dds=\int|D_X\cdot n_t|\dd\mu_X,\qquad
 \int_0^\pi\int_\RR N(t,s)\dds\ddt=2\ell(\FF).
\]
Define
\[
 e_I(t,s)=N(t,s)-\one_{I_t}(s)\one_{\{N(t,s)>0\}},\qquad
 E_I(t)=\int_\RR e_I(t,s)\dds.
\]
Every hit outside $I_t$ counts as excess. In the target interval, all but the first hit count. We have
\begin{equation}\label{eq:excess}
 E_I(t)=\int |D_X\cdot n_t|\dd\mu_X-w_Q(t)+\delta_t(\FF).
\end{equation}
For example, integration over a half-turn gives $2\ell(\FF)\ge 4-\pi\delta(\FF)$. We will need the distribution of the excess in $s$ as well.

\subsection{Adjacent tangent directions}\label{sec:price}
In the sector $x\ge y\ge0$ use the following vectors $(1,k)$ and prices $\ell$. The row labels give the scales.
\begin{center}
\small\setlength{\tabcolsep}{2.9pt}
\begin{tabular}{@{}crrrrrrrrr@{}}
\toprule
$10^6k$ &0&54000&157000&260000&375000&500000&646000&811000&1000000\\
$10^7\ell$&10000000&10000000&10109529&10317928&10664644&11162384&11886419&12856182&14124775\\
\bottomrule
\end{tabular}
\end{center}
Take all images under the eight symmetries of $Q$ and identify opposite vectors. This gives 32 labels $D_i$ with prices $\ell_i$. Choose signs when representing a displacement.

For adjacent representatives $D_i,D_j$ there is a unit vector $p$ such that $p\cdot D_i\ge\ell_i$ and $p\cdot D_j\ge\ell_j$. In the displayed sector use $p=(1-a^2,2a)/(1+a^2)$, with successive values of $10^6a$ given by
\[
    0,\quad52604,\quad103141,\quad154939,\quad
    209178,\quad266198,\quad325627,\quad385475 .
\]
The assertions follow by clearing denominators. Also $|D_i|\le c_0\ell_i$ for $c_0=501/500$, by squaring. For a displacement $d=rD_i+sD_j$ in the cone between the representatives, with $r,s\ge0$, set $a_d=r\ell_i+s\ell_j$. Then
\[
                |d|/c_0\le a_d\le p\cdot d\le |d|.
\]
For $d\ne0$ the weights $\lambda=(r\ell_i,s\ell_j)/a_d$ sum to one. Write
\begin{equation}\label{eq:price}
 h(\lambda)=\left|\lambda_0D_i/\ell_i+\lambda_1D_j/\ell_j\right|-1
          = |d|/a_d-1\ge0 .
\end{equation}
In sums over labels we extend the weights by zero to the other labels. The pair of adjacent representatives is understood when $h$ is used.

\subsection{Coupling before and after replacement}\label{sec:couple}
Write $mT$ for the sum of the prices $a_d$ on an original list. Draw a segment with probability proportional to its price and then choose a uniform point on it. Denote this probability measure by $\sigma$. The state includes its weights even at points where two segments overlap. Equation~\eqref{eq:price} gives
\begin{equation}\label{eq:mean}
  1/c_0\le m\le1,\qquad \int h(\lambda)\dd\sigma=1/m-1=:\xi.
\end{equation}
Divide each original segment into $k$ equal pieces. Replace each piece by the two successive steps $rD_i/k,sD_j/k$, ignoring zero steps. Their path joins the original endpoints, so its projection contains the old projection in every direction. Its price is unchanged.

Use price divided by $T$ as parameter length on the new path. This gives a measure $\mu$ of mass $m$, velocity $\pm U_i$ on a step with label $i$, and probability measure $\nu$, where
\[
       U_i=TD_i/\ell_i,\qquad \nu=\mu/m.
\]
Let $z_i$ be the probability of label $i$ under $\nu$. Neither $m$ nor $z$ depends on $k$. Pass to a subsequence of lists along which they converge.

From a sample with law $\sigma$, select one of the two steps with probabilities $\lambda_0,\lambda_1$ and retain the relative parameter within the original small piece. The new sample has law $\nu$. Two independent applications of this construction have law $\nu\otimes\nu$.

First fix the original list and let $k\to\infty$. Both possible replacement positions converge to the sampled position. Almost surely the point is off the finite set of spatial boundaries. The relevant majorants and marks are continuous within a cell. The contact kernel has a distance factor and tends to zero at coincident positions. On each fixed list all the paths stay in a bounded set, so dominated convergence gives the same limits as mixing the labels at the original positions. We use this argument on the residual before bounding it by a discontinuous table of costs. For list number $n$, choose $k$ sufficiently large to put each of the finitely many required errors below $1/n$. Only then let $n\to\infty$.

\section{The comparison to be certified}\label{sec:residual}

An overline denotes expectation under $\nu$. Unless stated otherwise, two samples $X,Y$ are independent, with labels $i,j$. Let $u$ be the uniform probability vector on the 32 labels and put $z'=mz+(1-m)u$. Sections~\ref{sec:contact} and~\ref{sec:angular} construct a single-point quantity $F_X$, a symmetric nonnegative kernel $K_{XY}$ and a symmetric matrix $\Psi$ satisfying
\begin{equation}\label{eq:contact}
             m^2\E K_{XY}+4-2m\ov F-(z')^\top\Psi z'\le o(1).
\end{equation}
We first describe how this estimate enters the proof.

\subsection{Projection tests and the residual}
Choose the 28 normals $\eta$ in Section~\ref{sec:domain}, normalized by $\|\eta\|_1=1$, so the target interval is $[-1/2,1/2]$. For the subdivision count $n$ of each normal define
\[
  \varphi_j(v)=\one_{\{|v|\le1/2\}}(1-|n(v+1/2)-j|)_+,\quad
  b_j=\int_\RR\varphi_j(v)\dd v,\quad 0\le j\le n.
\]
Concatenate the coordinates over the normals. For a state with label $i$ the resulting 540-dimensional vector has entries
\[
         \beta_j(X)=|U_i\cdot\eta|\varphi_j(\eta\cdot X)-b_j .
\]
Integrating along the projected segments gives $m(\ov\beta+b)\ge b-o(1)$ coordinatewise. The linear scaling from unit normals causes no difficulty for the vanishing deficit. For any bounded majorant $\hb_X\ge\beta(X)$ we obtain $\ov{\hb}\ge\xi b-o(1)$.

Choose bounded vectors $P_X\ge0$ and $V_X$ and a symmetric entrywise nonnegative matrix $\mathsf A$. Define $C_X=P_X+\mathsf A\hb_X$ and
\begin{align}
 R_{XY}={}&F_X+F_Y+\Psi_{ij}-4-K_{XY}\notag\\
           &+C_X^\top\hb_Y+C_Y^\top\hb_X+V_X^\top V_Y .\label{eq:res}
\end{align}
The expected value of the second line is
\begin{equation}\label{eq:dual}
 2\ov P^\top\ov{\hb}+2\ov{\hb}^{\,\top}\mathsf A\ov{\hb}
                        +|\ov V|^2\ge-o(1).
\end{equation}
This uses independence, $\xi\ge0$, and boundedness in fixed dimensions. The entries of $V_X$ may have either sign. The matrix $\mathsf A$ need not be positive semidefinite.

\subsection{Cancellation of the price term}
The single-point and direction checks give a nonnegative vector $c$ such that
\begin{equation}\label{eq:point}
\begin{gathered}
 F_X+c^\top\beta(X)\le G,\qquad \Psi u\le\omega\one,\qquad
 G=\frac{1193}{500},\quad \omega=\frac{113}{10000},\\
 c^\top b=\frac{18636683551}{33600000000}.
\end{gathered}
\end{equation}
Let $F_X^+\ge F_X$ be the piecewise affine majorant used in the computation. Write $R^+$ for \eqref{eq:res} with both $F$ terms replaced by $F^+$, using a common upper rounding of $\Psi$ in \eqref{eq:contact}--\eqref{eq:point}.

Divide \eqref{eq:contact} by $m^2$ and use $z'/m=z+\xi u$. Since $1/m=1+\xi$, equations \eqref{eq:dual} and \eqref{eq:point} give
\begin{align}
 \E R^+_{XY} &\ge \E R_{XY}\notag\\
 &\ge 2\xi(4-\ov F-z^\top\Psi u)+\xi^2(4-u^\top\Psi u)-o(1)\notag\\
 &\ge 2A_*\xi+(4-\omega+2c^\top b)\xi^2-o(1)
       \ge 2A_*\xi-o(1),\label{eq:lower}
\end{align}
where $A_*=4-G-\omega=16027/10000$. In the last line we used $\ov F\le G-\xi c^\top b+o(1)$.

Set $S=2^{20}$ and $b_0=192$. For two original states at $X,Y$ with tangent weights $\lambda,\tau$, the local comparison to be checked is
\begin{equation}\label{eq:pair}
 S\left(\sum_{i,j}\lambda_i\tau_jR^+_{ij}(X,Y)
                  -A_*\big(h(\lambda)+h(\tau)\big)\right)+b_0
       \le E(X,Y).
\end{equation}
Each mixture uses the same position for its two possible labels. The right side is a nonnegative cost on pairs of original states. The notation suppresses dependence on the tangent cones. If $\iint E\dd\sigma_X\dd\sigma_Y\le e$ uniformly, Section~\ref{sec:couple} and \eqref{eq:mean} give
\begin{equation}\label{eq:upper}
             \E R^+_{XY}\le 2A_*\xi+(e-b_0)/S+o(1).
\end{equation}
Thus $e<192$ suffices. We now establish \eqref{eq:contact}, \eqref{eq:point} and \eqref{eq:pair} and bound $e$.

\section{Marked intersections on the whole plane}\label{sec:contact}

We give the version of the contact argument of \cite{wang} needed for the exterior as well as the interior. In this section fix a finite list with parameter measure $\mu$ and velocities $D_X$, later taken to be $\pm U_i$. Put
\[
 s_X=X\cdot n_t,\qquad v_X=X\cdot n'_t,\qquad a_X=|D_X\cdot n_t|.
\]
Then $s'_X=v_X$ and $v'_X=-s_X$. A mark $m_X(t)$ is a nonnegative $\pi$-periodic function vanishing when $a_X=0$. It is distinct from the mass $m$ of the parameter measure.

\subsection{The contact matrix}
For almost every $(t,s)$ there are finitely many hits, all with $a_X>0$. Define
\[
 B(t,s)=\sum_{X:\,s_X=s}\frac{m_X}{a_X}
       \begin{pmatrix}1&v_X\\v_X&v_X^2\end{pmatrix}.
\]
The matrix is positive semidefinite and has determinant
\[
        \det B=\frac12\sum_{X,Y:\,s_X=s_Y=s}
               \frac{m_Xm_Y}{a_Xa_Y}(v_X-v_Y)^2 .
\]
For $X\ne Y$ write $t_{XY}$ for the unique angle modulo $\pi$ at which $(X-Y)\cdot n_t=0$. At a contact of two segments with respective parameters $x,y$,
\[
 \mathrm ds-v_X\mathrm dt=(D_X\cdot n_t)\mathrm dx,\qquad
 \mathrm ds-v_Y\mathrm dt=(D_Y\cdot n_t)\mathrm dy.
\]
The absolute Jacobian from $(t,s)$ to $(x,y)$ is $|v_X-v_Y|/(a_Xa_Y)$. At the contact $|v_X-v_Y|=|X-Y|$. Thus for a positive $\pi$-periodic weight $w$ we have
\begin{equation}\label{eq:jac}
 \int_0^\pi\int_\RR w\det B\dds\ddt
   =\frac12\iint |X-Y|\,w(t_{XY})
                m_X(t_{XY})m_Y(t_{XY})\dd\mu_X\dd\mu_Y .
\end{equation}
The integrand on the right is taken as zero at $X=Y$. For segments on the same supporting line the velocity difference at a common transverse hit is zero. On the right the connecting line gives $a_X=a_Y=0$. For other segment pairs the change of variables is one-to-one off null sets, with angles taken modulo a half-turn. The factor $1/2$ accounts for ordered pairs.

\subsection{The fields and contact tests}\label{sec:fields}
Here are the hypotheses on the fields. We specify and verify them in Sections~\ref{sec:angular} and~\ref{sec:local}. Take smooth positive angular functions $r,d,\beta_*,p_0,q_0$ and put $w=1/r$. Let $H(t,s)$ be a smooth, bounded, positive definite symmetric matrix with trace bounded below by a positive constant. Write $h=\det H$ in this section. Take smooth real fields $A,\lambda,\chi,J$ with $\lambda>0$ and $\inf(1/2+w(A+\lambda))>0$. Under $(t,s)\mapsto(t+\pi,-s)$ the fields $\chi,H_{12}$ change sign and the other independent coefficients are unchanged. Define
\begin{align*}
 p&=A+r-r''/2-\chi^2/\lambda,\qquad b_*=\beta_*d\,p_0/p,\\
 q&=w(A\lambda-\chi^2)-(\lambda_{tt}+A_{ss}-2\chi_{ts}+s\lambda_s)/2
             +J_t-(\chi J/\lambda)_s-J^2/\lambda,\\
 C&=w(AH_{11}+2\chi H_{12}+\lambda H_{22})
       -H_{11,tt}-2H_{12,ts}-H_{22,ss}-sH_{11,s}-H_{11}/2 .
\end{align*}
Require $p\ge p_0,\ q\ge q_0,\ C\ge b_*$ everywhere. With $\eta=1/20$ and $\gamma=31/50$ define
\[
 Q_1=q-(1-\gamma)p_0q_0/p,\qquad
 \mathcal V_X=\tfrac12+w(A+2\chi v_X+\lambda v_X^2).
\]
At a hit all fields are evaluated at $(t,s_X)$. Choose a measurable factor $\rho_X\in[0,1]$, equal to one when $s_X\in I_t$. Use half-turn periodic extensions of $\rho_X$ and a measurable quantity $d_X$. We require $d_X$ to be uniformly bounded on bounded position sets. Marks are measurable in the state and continuous and piecewise smooth in $t$. On any bounded position set the number of pieces and the marks and their first two derivatives on each piece are uniformly bounded. Require
\begin{equation}\label{eq:marks}
 \Delta_X=\rho_X-\frac{m_X}{a_X}(1,v_X)H^{-1}(1,v_X)^\top\ge0,\qquad
 m_X''-\mathcal V_Xm_X\ge-a_Xd_X .
\end{equation}
Set the quotient to zero at $a_X=0$. The second inequality is distributional, so derivative jumps must be nonnegative. Write $\kappa_X=wh\Delta_X$.

\key{First hit} When $s_X\in I_t$ require
\begin{equation}\label{eq:first}
 d_X\le C-b_*+2\sqrt{Q_1\kappa_X}.
\end{equation}
\key{Extra hits} Require the height test \eqref{eq:height} below at every hit. Every hit outside the target is extra. The freedom to reduce $\rho_X$ there permits a smaller single-point cost.

\subsection{A scalar obstacle problem}\label{sec:obstacle}
On $\mathcal C=(\RR/2\pi\mathbb Z)\times\RR$ put
\[
 g=w\,\tr(B-H),\qquad a=\tfrac12+w(A+\lambda),\qquad
 \mathcal L=-\partial_{ss}-\partial_{tt}+s\partial_s+a .
\]
Conjugation by $H^{-1/2}$ sends each summand of $B$ to a positive semidefinite matrix of trace at most one by \eqref{eq:marks}. Each summand is therefore bounded above by $H$ in the matrix order. For this fixed finite list, $B$ is bounded and vanishes outside a finite strip. In particular $g$ is bounded and $g\le-k<0$ for large $|s|$.

\begin{lemma}\label{lem:obstacle}
There is a continuous nonnegative $Z\in H^2(\mathcal C)$, compactly supported in the $s$ direction, with
\begin{equation}\label{eq:obstacle}
 \mathcal LZ\ge g,\qquad \mathcal LZ=g\ \text{on }\Omega=\{Z>0\}
\end{equation}
almost everywhere. Its first and second weak derivatives vanish almost everywhere on the zero set.
\end{lemma}
\begin{proof}
Take a smooth cutoff $0\le\vartheta\le1$ equal to one on $(-\infty,0]$ and zero on $[1,\infty)$. Choose $R\ge1$ with $g\le-k$ for $|s|\ge R$ and $K>\|g\|_\infty/\inf a+1$. For sufficiently large $M_0$ the function
\[
 W_0=K\vartheta\big(\log(|s|/R)/M_0\big),\qquad W_0(0)=K
\]
satisfies $\mathcal LW_0\ge g$, since $|W_0''|+|sW_0'|=O(M_0^{-1})$ in the transition region.

Choose a larger symmetric strip containing its support in the interior and identify the two ends in $s$. Minimize over nonnegative $H^1$ functions on this torus the functional
\[
       \int \omega_0\left(\frac{|\nabla Z|^2+aZ^2}2-gZ\right),
            \qquad \omega_0=\exp(-s^2/2).
\]
The weight has a positive lower bound on the strip, so coercivity and weak lower semicontinuity give a minimizer. Compare it with $\min(Z,W_0)$ in the variational inequality and test the supersolution with $(Z-W_0)_+$. Subtraction gives
$\int\omega_0(|\nabla(Z-W_0)_+|^2+a(Z-W_0)_+^2)\le0$.
Thus $Z\le W_0$ and we may extend $Z$ by zero.

For any nonnegative $Y\in H^1$ on the torus use $Z+(\min\omega_0)(Y-Z)/\omega_0$ as competitor. It is a pointwise convex combination. Dividing out the constant gives
\[
 \int\nabla Z\cdot\nabla(Y-Z)\ge\int f(Y-Z),\qquad
 f=g-sZ_s-aZ\in L^2.
\]
Use the two opposite translates of $Z$ for $Y$ and add. With $\Delta_h$ the translation difference, the result and the elementary translation estimate give
\[
 \|\nabla\Delta_h Z\|_2^2
 \le \|f\|_2\|\Delta_{-h}\Delta_h Z\|_2
 \le |h|\|f\|_2\|\nabla\Delta_h Z\|_2 .
\]
Consequently $Z\in H^2$ and has a continuous representative in dimension two. Nonnegative variations and two-sided variations supported in $\Omega$ give \eqref{eq:obstacle}. Outside the strip the inequality holds because $g<0$. The vanishing of the derivatives follows by applying twice the fact that a Sobolev function has zero gradient almost everywhere on a level set.
\end{proof}

\subsection{From the determinant to an energy inequality}
Set
\[
 \mathsf L=
 \begin{pmatrix}
 Z_{ss}-w\lambda Z&-Z_{st}+w\chi Z\\
 -Z_{st}+w\chi Z& Z_{tt}-sZ_s-(1/2+wA)Z
 \end{pmatrix}.
\]
Let $J_0$ be the list of hits on a line, with multiplicity. Define $e_\rho=(N-1)_+$ in $I_t$ and $e_\rho=\sum_{J_0}\rho_X$ outside $I_t$. Expansion of the determinant using \eqref{eq:marks} yields
\[
 \det B=\det(B-H)+h\left(\sum_{X\in J_0}(\rho_X-\Delta_X)-1\right).
\]
In $\Omega$ the trace of $B-H+r\mathsf L$ is zero by \eqref{eq:obstacle}. A real symmetric two-by-two matrix of trace zero has nonpositive determinant. Denoting the entrywise inner product by a colon, we get
\[
     w\det B\le wh e_\rho-\sum_{J_0}\kappa_X
             -(B-H):\cof\mathsf L-r\det\mathsf L .
\]
Off $\Omega$ we have $\mathsf L=0$ and $\tr(B-H)\le0$. Here we claim just $w\det B\le wh e_\rho$. If $\det(B-H)\le0$ this follows from the expansion. Otherwise $B-H$ is negative definite, so the eigenvalues of $H^{-1/2}BH^{-1/2}$ are in $[0,1)$. Outside $I_t$ their product is at most their sum, bounded by $\sum\rho_X$. Inside $I_t$ use the bound one on the product if $N\ge2$, and $\det B=0$ if $N\le1$.

Unless stated otherwise integrals in this subsection are over $\mathcal C$ with measure $\mathrm ds\,\mathrm dt$. Integration by parts gives $\int H:\cof\mathsf L=-\int CZ$. For a smooth test function in place of $Z$, along the trajectory $s=s_X(t)$ we have
\[
 (1,v_X)\cof\mathsf L(1,v_X)^\top
        =\frac{\mathrm d^2}{\mathrm dt^2} Z(t,s_X(t))-\mathcal V_X Z(t,s_X(t)).
\]
In the integral of $B:\cof\mathsf L$, change $\mathrm ds$ on each segment to $a_X\dd\mu_X$ and transfer the two angular derivatives to $m_X$. For nonnegative tests, \eqref{eq:marks} gives $-\int B:\cof\mathsf L\le\int Z\sum_{J_0}d_X$. Nonnegative smooth mollifications with common compact support converge in $H^2$. Both integrals are continuous under this convergence, avoiding the need to restrict second weak derivatives to trajectories. Thus
\begin{equation}\label{eq:energy}
 \int w\det B\le \int wh e_\rho
       +\int_\Omega\left(-CZ+\sum_{J_0}(d_XZ-\kappa_X)\right)
       -\int r\det\mathsf L .
\end{equation}

The determinant on the right has a useful integral identity. In the second derivative terms,
\begin{align*}
 \int r(Z_{ss}Z_{tt}-Z_{st}^2)
       &=\int r'Z_s Z_{st}=-\tfrac12\int r''Z_s^2,\\
 \int\big(-rs Z_sZ_{ss}-rZZ_{ss}/2\big)&=\int rZ_s^2 .
\end{align*}
The remaining mixed terms give
\begin{align*}
 -\int AZ Z_{ss}&=\int(AZ_s^2-A_{ss}Z^2/2),\\
 -\int\lambda Z Z_{tt}&=\int(\lambda Z_t^2-\lambda_{tt}Z^2/2),\\
 \int 2\chi Z Z_{st}&=\int(\chi_{ts}Z^2-2\chi Z_sZ_t),\\
 \int(\lambda s Z Z_s+\lambda Z^2/2)&=-\int s\lambda_s Z^2/2 .
\end{align*}
Adding the term $w(A\lambda-\chi^2)Z^2$ and completing the square gives
\begin{equation}\label{eq:square}
 \int r\det\mathsf L
 =\int\left\{pZ_s^2+qZ^2+
            \lambda\big(Z_t-\chi Z_s/\lambda+J Z/\lambda\big)^2\right\}.
\end{equation}
Indeed $\int 2JZZ_t=-\int J_tZ^2$ and
$\int(-2\chi J/\lambda)ZZ_s=\int(\chi J/\lambda)_s Z^2$.
The identities extend from smooth functions by $H^2$ approximation.

If $s\in I_t$ and $N\ge1$, select the first hit in list order. By \eqref{eq:first} and $2\sqrt{\kappa_XQ_1}Z\le\kappa_X+Q_1Z^2$,
\[
      -CZ+d_XZ-\kappa_X\le-b_*Z+Q_1Z^2 .
\]
If the line misses $Q$ or there is no hit, use $-CZ\le-b_*Z$. This leaves exactly $e_I(t,s)$ extra hits. Discarding the square in \eqref{eq:square} leaves the positive coefficient $q-Q_1=(1-\gamma)p_0q_0/p$ after subtraction of $Q_1$.

\subsection{The height test for extra hits}\label{sec:height}
Fix almost any $t$. Let $z=\max_s Z(t,s)$, $E=E_I(t)$ and $B_0=\beta_*dp_0$. Since $p b_*=B_0$, the arithmetic--geometric mean inequality gives
\begin{align}
 \mathcal E&=\int_\RR \left(pZ_s^2+b_*Z+\frac{(1-\gamma)p_0q_0}p\,Z^2\right)\dds\notag\\
 &\ge 4\int_0^z\sqrt{B_0 u+(1-\gamma)p_0q_0 u^2}\dd u\notag\\
 &\ge \sqrt{\left(\tfrac83\sqrt{B_0}\,z^{3/2}\right)^2+
                      \left(2\sqrt{(1-\gamma)p_0q_0}\,z^2\right)^2} .\label{eq:oned}
\end{align}
For the first inequality integrate from a maximum to the zero region on either side. Reversals along either path can only increase the integral with $|Z_s|$. For the second use the triangle inequality for the integral of the two-component vector with entries $\sqrt{B_0u}$ and $\sqrt{(1-\gamma)p_0q_0}\,u$.

Assume $E\le M(t)$ for the positive function specified in Section~\ref{sec:angular}. Put
\[
 C_*=\frac1{1-\eta}=\frac{20}{19},\quad
 z_*=\frac{d M^2}{16\beta_*p_0},\quad
 y_*=\frac{3M}{16\beta_*}\sqrt{\frac{(1-\gamma)q_0}{p_0}} .
\]
The promised test is
\begin{equation}\label{eq:height}
\begin{gathered}
 d_X\le d\,\mathcal H_{y_*}\!\left(\frac{\kappa_X}{d z_*}\right),\\
 \mathcal H_y(K)=\inf_{\substack{u>0\\0<v\le1}}
  \left(\frac Ku+\frac{2\sqrt{u+y^2u^2}}{3v}+\frac{C_*v^2}{3u}\right).
\end{gathered}
\end{equation}
If $Ez=0$ there is no positive contribution from extra hits. Otherwise substitute $u=z/z_*$ and $v=E/M$. The infimum is nonnegative, whence
\[
 3v\big((d_X/d)_+u-\kappa_X/(d z_*)\big)
           \le 2u^{3/2}\sqrt{1+y_*^2u}+C_*v^3 .
\]
Multiply by $dz_*M/3$. The left side bounds $E(d_X Z-\kappa_X)$ from above on $\Omega$. The first term on the right becomes the last line of \eqref{eq:oned}, and the second becomes $C_*d^2 E^3/(48\beta_*p_0)$. Off $\Omega$ the contribution is zero and the right side remains nonnegative. The extra hits, counted with $\mathrm ds$, have total mass $E$. Summing and integrating the bound and dividing by $E$ therefore charges the energy $\mathcal E$ just once.

\subsection{Two finite ways to establish the height test}\label{sec:heightcert}
As an infimum of increasing affine functions of $K$, $\mathcal H_y(K)$ is increasing in the weak sense and concave in $K$. It is also nondecreasing in $y\ge0$. We may use chords between certified lower bounds, the last lower bound beyond the last knot, and a downward rounding of $y$.

For fixed $u>0$, minimization in $v$ gives
\[
 v=\min\left(1,\left[u^3(1+y^2u)/C_*^2\right]^{1/6}\right).
\]
Let $u_*$ be the unique positive root of $u^3(1+y^2u)=C_*^2$. To certify a proposed lower bound $H_0$ it suffices to check
\[
 H_0\le\frac Ku+
 \begin{cases}
   (C_*(1+y^2u))^{1/3},&0<u\le u_*,\\
   \dfrac23\sqrt{u+y^2u^2}+\dfrac{C_*}{3u},&u\ge u_* .
 \end{cases}
\]
Cubing the first comparison and squaring the second when its left side after rearrangement is positive gives the two tests
\begin{align*}
 C_*(1+y^2u)u^3-(H_0u-K)^3&\ge0,\\
 4u^3(1+y^2u)-(3H_0u-3K-C_*)^2&\ge0 .
\end{align*}
The latter is needed only for $3H_0u\ge3K+C_*$. Rational bisection encloses $u_*$. Extend the first interval to the upper endpoint of this enclosure and the second to the lower endpoint, retaining the sign restriction. For a half-line substitute $u=u_0+t/(1-t)$ and clear the denominator $(1-t)^4$.

Here and below, a polynomial on $[0,1]$ is nonnegative if its coefficients in the Bernstein basis $\binom nk t^k(1-t)^{n-k}$ are nonnegative. The basis functions are nonnegative and sum to one. We use tensor products on rectangles. When the sign is undecided we may bisect, requiring both children to pass. Reaching a depth limit without a bound is a failure. The checker \code{height.py} treats 29 rows of 85 entries each and compares the table used in the compiled code with the rational data.

\key{A second sufficient condition} Set
\[
 Q_2=\frac{2\sqrt{\eta(1-\gamma)p_0q_0}}{M}.
\]
We may instead require $d_X\le\alpha d+2\zeta\sqrt{Q_2\kappa_X}$ with nonnegative parameters passing the following test. Put $D=\sqrt\eta\,\zeta^2$. Use
$2\zeta\sqrt{Q_2\kappa_X}\,z\le\kappa_X+\zeta^2Q_2z^2$ and write
\[
 z=\frac{dE^2x^2}{16\beta_*p_0},\qquad v=(E/M)^2,\qquad y=y_* .
\]
To bound $E(\alpha d z+\zeta^2Q_2 z^2)$ by the last line of \eqref{eq:oned} plus the allowed cubic term, divide by $d^3E^3/(48B_0)$. It suffices to prove
\begin{equation}\label{eq:alt}
 3\alpha x^2+2D y v x^4-2x^3\sqrt{1+vy^2x^2}\le C_*
       \quad(x\ge0,\ 0\le v\le1).
\end{equation}
Varying $E/M$ and $z/z_*$ arbitrarily proves \eqref{eq:height} as well. The left side is convex in $v$. At $v=0$ check $\alpha^3\le C_*$. At $v=1$ set $t=1/x^2$ for $x>0$ and check
\[
            3\alpha t+2Dy-C_*t^2\le2\sqrt{t+y^2},
       \qquad t\ge0,\quad 0.21\le y\le0.35.
\]
For large $t$ the left side is nonpositive. On the remaining rectangles use a sign test followed as necessary by squaring and the Bernstein test. We use $2236068/10^7$ as an upper bound on $\sqrt\eta$.

\key{Mixing parameters} Let $p_i\ge0$ sum to one, with $R_i>0$ and $25/26\le R_j/R_i\le26/25$. To treat $\ov\alpha=\sum p_i\alpha_i$ together with $\ov D=\sum p_iR_iD_i/\sum p_iR_i$, consider the pair
\[
 \left(\frac{\alpha_iR_j+\alpha_jR_i}{R_i+R_j},
       \frac{D_iR_i+D_jR_j}{R_i+R_j}\right).
\]
Average over ordered pairs with weights $p_ip_j(R_i+R_j)/(2\sum p_iR_i)$. The result is exactly $(\ov\alpha,\ov D)$. Feasibility in \eqref{eq:alt} is convex in these two parameters. For fixed $i,j$ the displayed pair varies along a line segment as the ratio varies. It suffices to check the two endpoint ratios, interchanging $i,j$ to get the other endpoint. The file \code{energy.py} verifies the $17^2$ ordered combinations.

\subsection{Normalization}\label{sec:normal}
Insert the height estimate into \eqref{eq:energy} and use \eqref{eq:square}. The resulting inequality no longer contains $Z$. Its two sides are invariant under the half-turn change of coordinates, whether or not $Z$ was chosen invariant. Dividing by two and using \eqref{eq:jac} yields
\begin{align}
 &\frac12\iint |X-Y|\, w(t_{XY})m_X(t_{XY})m_Y(t_{XY})\dd\mu_X\dd\mu_Y\notag\\
 &\hspace{7mm}\le
 \int_0^\pi\int_\RR wh e_\rho\dds\ddt+
       \int_0^\pi\frac{C_*d^2 E_I(t)^3}{48\beta_*p_0}\ddt .\label{eq:half}
\end{align}
For fixed $t$, subtract exactly one hit at every covered point of $I_t$. The change to the projected coordinate gives
\[
 \int_\RR wh e_\rho\dds
 \le\int (wh)(t,s_X)a_X\rho_X\dd\mu_X
       -\int_{I_t} wh\dds+\delta_t\sup_s (wh)(t,s).
\]
The last term integrates to $o(1)$ for our sequence, by the global bounds on $w,H$. Define
\begin{align}
 W&=\int_0^\pi\int_{I_t}wh\dds\ddt,\qquad
 L_3(t)=\frac{d^2}{12(1-\eta)\beta_*p_0},\notag\\
 F_X&=\frac2W\int_0^\pi (wh)(t,s_X)a_X\rho_X\ddt,\qquad
 K_{XY}=\frac2W|X-Y|\,w(t_{XY})m_X(t_{XY})m_Y(t_{XY}).\label{eq:defFK}
\end{align}
Here $W>0$. Put $K_{XX}=0$. An identically zero mark at one end kills the pair kernel, but the corresponding $F_X$ still includes the angles with $s_X\in I_t$. Multiply \eqref{eq:half} by $4/W$ and substitute $\mu=m\nu$ to get
\begin{equation}\label{eq:cubic}
        m^2\E K_{XY}+4-2m\ov F
        \le\frac1W\int_0^\pi L_3(t)E_I(t)^3\ddt+o(1).
\end{equation}
The remaining analytic tasks are to certify the fields and marks, justify $E_I\le M$ eventually, and bound the cubic term by a quadratic form.

\section{Directions and coefficient fields}\label{sec:angular}

\subsection{A uniform bound on the excess}
For a probability vector $p$ and a normal $n\ne0$ write
\[
 D(p,n)=\sum_i p_i|U_i\cdot n|-\|n\|_1 .
\]
Take $p$ to be the subsequential limit of $z'=mz+(1-m)u$. By \eqref{eq:excess} the actual excesses of the replacement lists converge uniformly to
\[
 0\le E_\infty(t)=\lim\left(m\sum_i z_i|U_i\cdot n_t|-w_Q(t)\right)
             \le D(p,n_t).
\]
The extra term on the right comes from the nonnegative projections of the missing mass $(1-m)u$. The actual contact integral continues to use $\mu$.

Use the representative normal $(1,k)$, $0\le k\le1$, and the square symmetries. Let $c_i(k)=|U_i\cdot(1,k)|-1-k$. For $n_j=(D_{j,2},-D_{j,1})$ put $B_{ji}=|U_i\cdot n_j|-\|n_j\|_1$. We have $Bp\ge0$. At $k_\ell=\ell/20$ the certificate supplies a nonnegative vector $a_\ell$. Thus
\[
 D(p,(1,k_\ell))\le q_\ell=
        \max_i\left(c_i(k_\ell)+\sum_j a_{\ell,j}B_{ji}\right).
\]
By convexity in $k$, linear interpolation of the $q_\ell$ gives an upper bound $q(k)$. Define, with $k=\tan t$ in the representative sector and by symmetry elsewhere,
\[
 P_3(k)=\frac{833-956k+932k^2-242k^3}{1000},\qquad
 M(t)=\frac{P_3(k)}{\sqrt{1+k^2}} .
\]
On each interval \code{directions.py} checks that the four cubic Bernstein coefficients of $P_3-q$ are strictly positive. If the endpoint values are $a,b$, the inner coefficients are $a+(P_3-q)'(k_\ell)/60$ and $b-(P_3-q)'(k_{\ell+1})/60$, using one-sided derivatives. This gives a uniform strict margin. A symmetry permutes the components of $p$ and preserves the constraints. Hence eventually
\begin{equation}\label{eq:M}
                   0\le E_I(t)\le M(t)\quad\text{for every }t .
\end{equation}

\subsection{Checking the fields on a compact rectangle}\label{sec:compact}
The fields of Section~\ref{sec:fields} can grow in $s$. We check the required signs after a change of variables. Set
\[
 k_0=121/625,\quad Y=\cos 4t,\quad S_t=\sin 4t,\quad
 y=\frac{s^2}{k_0+s^2},\quad z=1-y .
\]
Here $z$ is a local coordinate. Each of 37 rows in \code{field.json} consists of six integers to be divided by $10^{12}$. They give the coefficients in $1,\cos4t,\ldots,\cos20t$, hence polynomials in $Y$ by the Chebyshev recurrence. The first 13 rows are
\[
          r,\ A_0,\ X,\ \Lambda_0,\ d,\ \beta_*,\
          \tilde j_0,\ Y_1,\ \Lambda_1,\ \tilde T_0,\ \tilde T_1,\ \tilde j_1,\ R_0 .
\]
Here $X$ denotes a coefficient. The remaining rows, in three successive groups of eight, are degree-seven Bernstein coefficients in $y$ for $B,D,\tilde O$. Removing a tilde means multiplying by $S_t$. Put
\begin{align*}
 H_{11}&=zB,\qquad H_{22}=k_0D,\qquad H_{12}=szO,\\
 A&=A_0+Xs^2/k_0+Y_1y,\qquad \Lambda=k_0\lambda=\Lambda_0+\Lambda_1y,\\
 T_s&=T_0+T_1y,\qquad \chi=sT_s/k_0,\qquad j=k_0J=\Lambda_t/2+j_0+j_1y,\\
 p_0&=A_0+r-r''/2,\qquad q_0=q(t,0)-R_0/k_0 .
\end{align*}
The subscript in $T_s$ denotes evaluation at a position. Angular derivatives keep $s$ fixed. These choices have the required half-turn transformation. Under reflection of the normal by a square symmetry reversing orientation, $O,T_s$ and $v_X$ reverse sign.

For clarity we record the sign computation. With $A_z=z(A_0+Y_1y)+Xy$, use $s y_s=2yz$ and $k_0 y_{ss}=2z^2(1-4y)$ to obtain
\begin{align*}
 zp={}&zp_0+y(X+Y_1z-T_s^2/\Lambda),\\
 k_0zq={}&w(A_z\Lambda-yT_s^2)\\
 &+z\big[-X-Y_1z^2(1-4y)-\Lambda_1yz
       +\partial_t(T_s+2yzT_1+j_0+j_1y)\\
 &\hspace{14mm} {}-j^2/\Lambda-T_sj/\Lambda-2yz\,\partial_y(T_sj/\Lambda)\big],\\
 C={}&w(A_zB+\Lambda D+2yT_sO)-z B_{tt}\\
 &-2z\big[(1-2y)O_t+2yzO_{ty}\big]
      -2z^2\big[(1-4y)D_y+2yzD_{yy}\big]\\
 &-2yz(z B_y-B)-zB/2 .
\end{align*}
The $\Lambda_{tt}/(2k_0)$ term in $J_t$ cancels. Apply
$\partial_t f(Y)=-4 S_t f'(Y)$ and
$\partial_t(S_t f(Y))=4[Y f-(1-Y^2)f']$, and eliminate $S_t^2=1-Y^2$.

On $[-1,1]\times[0,1]$, the file \code{fields.py} proves strict positivity of the following thirteen polynomials after cancellation of denominators, using the polynomial extensions at $y=1$,
\begin{align*}
 &r,\ B,\ D,\ BD-yO^2,\ d,\ \beta_*,\ p_0,\ \Lambda,\ r\Lambda_0 k_0 q_0,\\
 &(X+Y_1z)\Lambda-T_s^2,\qquad r\Lambda_0\Lambda^2 k_0z(q-q_0),\\
 &r(Cp-\beta_*dp_0)z\Lambda,\qquad A_z+z(r/2+\Lambda/k_0).
\end{align*}
The last expression is $rz(1/2+w(A+\lambda))$, so compactness gives a positive lower bound on the required coefficient. Also $h=k_0z(BD-yO^2)>0$ for finite $s$. Since $|s|z\le\sqrt{k_0}/2$, $H$ is bounded, and its trace is at least $k_0\min D>0$. No uniform lower bound on $h$ at infinity is needed.

For these checks substitute $Y=2v-1$. The $j$th degree-$n$ Bernstein coefficient of the monomial $v^i$ is $\binom ji/\binom ni$ if $j\ge i$, and zero otherwise. Apply this coordinatewise and bisect as needed, using integer comparisons. Substitution of $Y=1-8k^2/(1+k^2)^2$ into $y_*^2$ in \code{energy.py} also gives $0.21<y_*<0.35$ by clearing positive denominators and using the same sign test.

\subsection{Bounding the cubic by a quadratic form}\label{sec:psi}
Return to the limiting probability vector $p$ and write $E=D(p,n_t)$. The file \code{squares.json} specifies auxiliary velocities $U'_a$ given by the square images of four directions with slopes $0,0.268,0.577,1$ and their speeds, together with the zero vector, for 13 labels in all. Each $U_i$ is a linear combination of two signed nonzero auxiliary velocities with nonnegative coefficients summing to at most one. The code solves the two-by-two systems and checks both coordinates and the sum exactly. Put the remaining coefficient on the zero vector, obtaining a stochastic matrix $P$. It has a different role from the spatial multipliers $P_X$ of \eqref{eq:res}.

Write $v=P^\top p$, $\widetilde E=\sum_a v_a|U'_a\cdot n_t|-w_Q(t)$ and $\delta=\widetilde E-E\ge0$, by the triangle inequality. For any real $b(t)$ put $m_0=(\widetilde E+E)/2$. Then
\[
 \widetilde E^3-E^3=3\delta m_0^2+\delta^3/4
                    \ge3\delta(2bm_0-b^2).
\]
Use an enclosure $0<W_-\le W\le W_+$. Multiply the last expression by $L_3/W_-$ and integrate. This gives a quadratic form in $p$, homogenizing constant factors with $\sum p_i=1$. Denote an entrywise lower bound for its symmetric matrix by $R$.

The group $\GG$ of permutations induced on unoriented labels by square symmetries has four elements. Use linear forms $H_j(v)$ chosen from the coordinates, positive multiples of $\widetilde E$ at normals perpendicular to the nonzero auxiliary velocities, and the form $(\max_i P_{i0})\sum_a v_a-v_0$ where $0$ denotes the zero label. All are nonnegative on $v$ and its images $gv$. For the normal tests this follows from $\widetilde E\ge E\ge0$ in every direction. The zero label is fixed.

For a symmetric invariant matrix $A_3$ and ten rational factors $S_j$ supplied in the certificate, form the homogeneous cubic
\begin{equation}\label{eq:poly}
 (v^\top A_3 v)\sum_a v_a
 -\frac1{W_-}\int_0^\pi L_3\widetilde E^3\ddt
 -\frac1{|\GG|}\sum_{g\in\GG}\sum_j H_j(gv)\|S_j^\top gv\|^2 .
\end{equation}
In $\widetilde E$ use $w_Q(t)\sum v_a$ for the width. Divide each monomial coefficient by the number of distinct permutations of its three indices. For example, the first term then has coefficient $(A_{3,ab}+A_{3,ac}+A_{3,bc})/3$ at $a,b,c$. The checker \code{squares.py} obtains lower bounds of at least $-\ep_3$ for all $\binom{15}3=455$ normalized coefficients, with
$\ep_3=3777781/(5\cdot10^{12})$.
Since $v$ has nonnegative entries, \eqref{eq:poly} is at least $-\ep_3(\sum v_a)^3$.

It follows that $\int_0^\pi L_3 E^3\ddt/W_-$ is bounded above by the quadratic form with matrix
\[
                  P A_3 P^\top+\ep_3\one\one^\top-R.
\]
The left side is invariant under the square symmetries of $p$, and the feasibility condition on $p$ is invariant as well. Average the four permuted forms. Since $W_-/W\in[W_-/W_+,1]$, replacing each resulting entry $a$ by $\max(a,aW_-/W_+)$ is valid for either sign. Round upward first to multiples of $10^{-13}$ and then to multiples of $1/S$ to obtain $\Psi$ as used in \eqref{eq:contact}--\eqref{eq:point}.

\subsection{Enclosing the angular integrals}\label{sec:int}
Parametrize four charts by $k\in[0,1]$ with positive length element $\mathrm dk/(1+k^2)$. Cut at $j/40$ and all changes of sign of projection velocity. This gives 47 subintervals in the representative parameter. On each, $E,\widetilde E$ multiplied by $\sqrt{1+k^2}$ are affine in $k$. The certificate chooses $b(t)\sqrt{1+k^2}$ to be constant on each subinterval. Thus all entries above use just four moments per subinterval,
\[
          \int_{k_l}^{k_r} k^j L_3(t)(1+k^2)^{-5/2}\dd k,
           \qquad 0\le j\le3.
\]
After division by $W_-$ the checker rounds the lower endpoints down to multiples of $10^{-21}$ and verifies an error of at most $2\cdot10^{-21}$ for each moment. Multiply this error by the sum of absolute coefficient values of the corresponding cubic product. Add it for the cubic upper bounds and subtract it for the lower bounds used in $R$.

For the inner integral in $W$ substitute $s=\sqrt{k_0}\tan a$. Then $y=\sin^2 a$, $z=\cos^2 a$ and
\[
 (wh)\dds=k_0^{3/2}\,w(BD-yO^2)\dd a .
\]
Set $a_0=\arctan((1+k)/(2\sqrt{k_0(1+k^2)}))$. The integrals $J_j=\int_0^{a_0}\sin^{2j}a\dd a$ follow from $J_0=a_0$ and
$2jJ_j=(2j-1)J_{j-1}-\sin^{2j-1}a_0\cos a_0$.
The computation includes both sides in $s$ and all four charts.

The files \code{angle.py} and \code{taylor.py} subdivide these intervals further. In a variable on $[-1,1]$ they keep polynomials of degree at most 16 and a uniform remainder using denominator $10^{40}$. Products charge all discarded coefficients by absolute value. A candidate $q$ for the reciprocal of $f>0$ has error bounded by $\sup|1-fq|/\inf f$. A positive candidate $q$ for $\sqrt f$ has error at most $\sup|f-q^2|/\inf q$. The arctangent is reduced to arguments of magnitude below $1/2$ and the alternating series is bounded by its first omitted term. Integrate the monomials exactly, enclose the sum by outward rounding and allow for the uniform remainder on the interval.

We have proved $\int_0^\pi L_3 E^3\ddt/W\le p^\top\Psi p$. In \eqref{eq:cubic} use uniform convergence of the actual excess to $E_\infty$, $0\le E_\infty\le E$, and $z'\to p$. This gives \eqref{eq:contact} provided the local mark conditions hold.

\section{Constructing the marks and single-point bounds}\label{sec:local}

\subsection{Two slope charts}
For $\|X\|_\infty\le5/4$ apply a square symmetry to both the position and the label, moving the position into $0\le y\le x\le5/4$. The triangular mesh is specified in Section~\ref{sec:domain}. If a point lies in more than one closed cell, fix a choice independently of the angle.

Write $U_i=c_iD_i$ with $c_i=T/\ell_i$. The two charts for the normal are
\[
 e(k)=(1,k)\ \text{or}\ (-k,1),\qquad
 -1\le k\le1,\quad c=(1+k^2)^{-1/2},\quad n_t=c e(k).
\]
We have $\mathrm dt=c^2\dd k$. Set $L=|D_i\cdot e(k)|$, so $a_X=c_i c L$. Seek $m_X(t)=c_i c\,u_X(k)$ with $u_X\ge0$. With primes on $u$ denoting $k$-derivatives,
\[
       \frac{\mathrm d(cu)}{\mathrm dt}=\frac{u'}c-kcu,\qquad
       \frac{\mathrm d^2(cu)}{\mathrm dt^2}=c^{-3}u''-cu .
\]
Define the following local quantities, with $h=\det H$ and all fields evaluated at $(t,s_X)$,
\begin{align*}
 T_X&=H_{22}-2v_XH_{12}+v_X^2H_{11},&
 \Delta^{\rm alg}&=\rho_X h L-u_XT_X,\\
 B_X&=c^4(1+\mathcal V_X)u_X-u_X'',&
 U&=c^4(C-b_*),\qquad F=c^4d,\\
 Y&=4wQ_1c^8,& Z&=4wQ_2c^8 .
\end{align*}
Here $F$ is distinct from $F_X$, and $Z$ is a local coefficient. For $L>0$, $\kappa_X=w\Delta^{\rm alg}/L$ and the differential inequality becomes $B_X\le c^4L d_X$. Start with $\rho_X=1$. Sufficient conditions are
\begin{equation}\label{eq:local}
\begin{aligned}
 \Delta^{\rm alg}&\ge0,\qquad B_X\le U L+\sqrt{\Delta^{\rm alg} YL},\\
 B_X&\le\alpha F L+\zeta\sqrt{\Delta^{\rm alg} ZL}.
\end{aligned}
\end{equation}
The second line uses Section~\ref{sec:heightcert}. For $L>0$ set $d_X=(B_X)_+/(c^4L)$. Both right sides are nonnegative, so this choice satisfies the two tests. It stays bounded by the first test with $\rho_X=1$, since $\kappa_X\le wh$ and the positions and angles here form a compact set. This choice of $d_X$ does not change when we reduce $\rho_X$ below. At a tangency take $d_X=0$ and use the zero values and derivative jumps checked below.

\subsection{Quartic pieces and derivative jumps}
Each chart has 256 panels. Every zero of $L$ and the slope zero are knots. The checker compares the knots in \code{table.py} and \code{mesh.json} and verifies the sign condition on the two endpoints of each projected velocity. Thus $L$ is affine on each panel.

At each vertex and label \code{proposal.hpp} supplies two sequences of candidates. Only their rounded integer values, with denominators $10^{14}$ and $10^9$, enter the proof as $u_j,r_j$. On a panel of length $b=k_{j+1}-k_j$ put $\theta=(k-k_j)/b$ and prescribe
\[
      u(k_j)=u_j,\quad u(k_{j+1})=u_{j+1},\quad
      -u''=L(k)\big((1-\theta)r_j+\theta r_{j+1}\big).
\]
These data determine a polynomial of degree at most four. Write $A=L_jr_j$, $D=L_jr_{j+1}+L_{j+1}r_j$, $C=L_{j+1}r_{j+1}$. Its degree-four Bernstein coefficients are those of the linear chord plus
\[
       \frac{b^2}{48}\big(0,\ 3A+D+C,\ 2(A+D+C),\ A+D+3C,\ 0\big).
\]
Check each coefficient for nonnegativity and check $u_j=0$ whenever $L_j=0$.

For adjacent panels of lengths $g,b$, with successive endpoints $-,0,+$, take $\iota=0$ within a chart and $\iota=1$ at a chart change. The derivative test is
\begin{align*}
 &\frac{u_0-u_-}g+\frac{u_0-u_+}b-\iota u_0\\
 &\quad\le\frac g{12}\big[(L_-+L_0)r_-+(L_-+3L_0)r_0\big]
       +\frac b{12}\big[(L_++L_0)r_++(L_++3L_0)r_0\big].
\end{align*}
Integrating $-u''$ shows that this is equivalent to a nonnegative jump of the angular derivative. At the change from $k=1$ to $k=-1$, $c$ is unchanged and the term $-kcu$ in the derivative gives the correction $-\iota u_0$. At $L_0=0$ a nonnegative continuous function taking the value zero has the required one-sided derivative ordering. The two charts are joined cyclically.

Interpolate the marks barycentrically in the three spatial vertices and multiply by a common $\sigma_T\in[0,1]$ depending on the triangle and label alone. This preserves the jump signs and nonnegativity. The resulting functions have the required piecewise regularity.

\subsection{Bounding interpolation errors}\label{sec:interpolation}
For \eqref{eq:local} we need lower bounds for $h,U,F,Y,Z$ and upper bounds for $T_X,c^4(1+\mathcal V_X)$. Each is enclosed by interpolation at three vertices and two slope endpoints, with errors as follows.

For a twice differentiable function $f$ on a panel of length $b$ let $\mathcal I f$ be its endpoint chord. Then
\[
  -\frac{b^2}8\sup(f'')_+
       \le f-\mathcal I f\le\frac{b^2}8\sup(-f'')_+ .
\]
Apply this at every spatial vertex. For derivative bounds subdivide the panel further and enclose the union of the resulting ranges. The files \code{coeff.hpp} and \code{interval.hpp} propagate intervals for a value, its derivative and half its second derivative, with directed rounding on a grid of denominator $2^{34}$. Square-root endpoints are checked by integer squaring.

At fixed slope take a random vertex with the barycentric probabilities. Its $(s,v)$ coordinates have means given by the point of evaluation. Write $D_s,D_v$ for their ranges. For $f=f(s)$, Taylor expansion at the mean and $\var(s)\le D_s^2/4$ give the same bounds with $D_s$ replacing $b$. Both functions needing upper bounds have form $f(s,v)=a(s)+b_1(s)v+d_1(s)v^2$ with $d_1>0$. The pure $v$ curvature helps for an upper bound at the mean. By Cauchy--Schwarz the value at the mean exceeds the vertex interpolant by at most
\[
           \frac{D_s^2}8\sup(-f_{ss})_+
                   +\frac{D_sD_v}4\sup|f_{sv}|.
\]
Completing the square in the second differential instead gives the bound
\[
          \frac{D_s^2}8\sup\left(-f_{ss}+\frac{f_{sv}^2}{2d_1}\right)_+ .
\]
Use the smaller bound if a strictly positive lower bound for $d_1$ is available. These spatial errors are uniform on the slope panel. Add them to the angular errors with the appropriate sign at the six endpoints. The polynomials in $y=s^2/(k_0+s^2)$ can be re-expanded at any of $1/8,3/8,5/8,7/8$. Each re-expansion is an exact identity on the entire range.

\subsection{A coefficient test on the product domain}
Use the degree-five Bernstein basis in slope and the degree-two triangular basis $\lambda_v^2,\,2\lambda_v\lambda_w$ for $v<w$ in barycentric coordinates. Here $\lambda_v$ are spatial weights. The product basis is nonnegative and sums to one. Multiplying a linear factor $(a,b)$ by a quartic with coefficients $(u_0,\ldots,u_4)$ gives coefficient
\[
         \frac{(5-j)a u_j+j b u_{j-1}}5,\qquad 0\le j\le5,
\]
where an out-of-range term is zero. A spatial cross coefficient averages the two assignments of the factors to the two vertices. There are 36 coefficients per triangle, panel and label.

Let $b_j$ denote upper coefficients for $B_X$ and let $\delta_j,u_j,f_j,y_j,z_j$ denote nonnegative lower coefficients for $\Delta^{\rm alg},UL,FL,YL,ZL$. With $w_j$ the product basis functions, the tests are
\[
     b_j\le u_j+\sqrt{\delta_j y_j},\qquad
     b_j\le\alpha_j f_j+\zeta_j\sqrt{\delta_j z_j}.
\]
For the first test multiply by $w_j$, sum, and use Cauchy--Schwarz. For the second put $f=\sum w_j f_j$ and $Z'=\sum w_j z_j$. Then
\[
 \sum w_j b_j\le
       f\sum_j\frac{w_j f_j}f\alpha_j+
       \sqrt{\sum_j w_j\delta_j}\,\sqrt{Z'}\,
       \sqrt{\sum_j\frac{w_j z_j}{Z'}\,\zeta_j^2}.
\]
These are precisely the two weighted means of Section~\ref{sec:heightcert} with $p_j=w_jf_j/f$ and $R_j=z_j/f_j$. The two angular coefficients are multiplied by $L$ with the same nonnegative weights. It suffices to check the ratio of the two conservative endpoint values of $Z/F$ lies in $[25/26,26/25]$. An exact zero at a tangent has $L=u_X=u_X''=0$ and can be omitted. If all weight lies on such coefficients we are at the tangent itself.

The scale $\sigma_T$ is a multiple of $2^{-20}$. The checker \code{marks.cpp} starts at one and reduces it by bisection when a coefficient fails. Reducing the scale increases the determinant slack and scales $B_X$ by the same factor, preserving every previous test. A nonpositive upper coefficient stays nonpositive. Scale zero always works. Each required nonnegative lower coefficient is checked.

\subsection{Reducing the charge outside the target}\label{sec:discount}
For a fixed triangle, panel and label let $\underline h_v(k)$ be the linear lower bound for $h$ at vertex $v$ after the above error allowances. Write $h_v^*$ for its smaller endpoint value. Choose $0\le r_v\le1$. Only when $s_X$ is strictly outside $I_t$ put
\[
           h(1-\rho_X)=\sum_v\lambda_v r_vh_v^*.
\]
On $I_t$, including its endpoints, retain $\rho_X=1$. Since $h\ge\sum_v\lambda_v\underline h_v(k)\ge0$ and $h>0$, this gives $\rho_X\in[0,1]$ and
$\rho_X h\ge\sum_v\lambda_v(1-r_v)\underline h_v(k)$.
The actual mark does not change, so no additional derivatives or jumps are introduced.

First certify the scale with \eqref{eq:local}. Outside the target only the determinant and the extra-hit condition must be rechecked. If $H_v$ is a lower coefficient for $\underline h_vL$, reduce the diagonal coefficient by $r_vH_v$ and twice the cross coefficient by $r_vH_v+r_wH_w$. These are valid deductions even for downward rounded $H_v$ since $1-r_v\ge0$. Limit each deduction by the slack allowed by the corresponding test.

Alternatively use the table of Section~\ref{sec:heightcert}. Choose $\underline y\le y_*$ and $0<\tau_0\le wc^4/z_*$ throughout the panel. With the reduced $\delta_j$ require
\begin{equation}\label{eq:concave}
 b_j\le f_j\,\mathcal H_{\underline y}(\tau_0\delta_j/f_j)
                  \qquad(f_j>0).
\end{equation}
The map $(f,\delta)\mapsto f\,\mathcal H_{\underline y}(\tau_0\delta/f)$ is concave, positively homogeneous and nondecreasing in each argument. Indeed multiplying the expression in \eqref{eq:height} by $f$ makes it an infimum of linear functions of $f,\delta$ with nonnegative coefficients. At $f=0$ the infimum is zero. Thus the test survives weighted summation and substitution of the true values of $FL,\Delta^{\rm alg},y_*,wc^4/z_*$, since
\[
              \frac{wc^4\Delta^{\rm alg}}{z_* FL}
                          =\frac{\kappa_X}{d z_*}.
\]
Invert the lower chords of the height table and round the required determinant slack up. Use a single method for an entire block, requiring every coefficient to pass that method. Each $r_v$ is a multiple of $2^{-20}$.

\subsection{Panels crossing the target boundary}
Where all vertices project strictly outside on a full open panel on the same side, the entire reduction may be integrated. For the remaining panels group consecutive intervals within one chart and one sign of slope. For a fixed $\tau=\pm1$ set
\[
 R_i(k)=2\tau e(k)\cdot X_i-1-|k|,\qquad
 R_\lambda(k)=\sum_i\lambda_iR_i(k)
\]
for the three vertices $X_i$. These are affine on the group. A positive value of $R_\lambda$ certifies an exterior projection. In particular a full panel qualifies if both endpoint values are nonnegative for each vertex and at least one endpoint value per vertex is strictly positive.

For a group without a full deduction, start at an endpoint $k_0$ with all $R_i(k_0)\ge0$. Skip the group if no such endpoint is available. Let $k_1$ be the other end, $b=|k_1-k_0|$, $U_i=R_i(k_0)$ and $D=\max_i(U_i-R_i(k_1))_+$. Define
\[
 l_i=\begin{cases} b\min(1,U_i/D),&D>0,\\
                    b\one_{\{U_i>0\}},&D=0 .
       \end{cases}
\]
At a distance $0<z<\sum_i\lambda_i l_i$ from $k_0$, we have $R_\lambda>0$. For $D>0$ use $R_\lambda\ge\sum_i\lambda_iU_i-Dz/b$. For $D=0$ every term is nondecreasing and some positive-weight term starts strictly positive. The $l_i$ may be rounded down.

Let $g_v(z)$ be a nonnegative piecewise constant lower bound on $wc^3r_vh_v^* L$ for vertex $v$ and set
\[
 H_v(l)=\int_0^l\inf_{0<u\le z}g_v(u)\dd z .
\]
The running minimum makes $H_v$ nondecreasing and concave. Omitting the common factor $2c_i/W$ for the tangent label, the available reduction is at least
\[
 \sum_v\lambda_v H_v\left(\sum_i\lambda_i l_i\right)
    \ge\sum_{i,v}\lambda_i\lambda_v B_{iv},\qquad B_{iv}=H_v(l_i).
\]
Take $x_i\le B_{ii}$ and $x_i+x_j\le B_{ij}+B_{ji}$. Multiplying $\sum_i\lambda_i x_i$ by $\sum_j\lambda_j=1$ proves it is bounded by the last quadratic form. The integer checks verify these inequalities. Each group is used at most once, and deductions on disjoint groups add.

\subsection{The two interpolated tables}\label{sec:tables}
For $\rho_X=1$, the vertex integral defining $F_X$, with $2c_i/W$ omitted, is the sum over both charts of $\int Lg\dd k$ with $g=whc^3$. On a panel of length $b$, let $a\le\inf g''/2$. Then $g$ is bounded above by its chord minus $ab^2\theta(1-\theta)$. Integrating against the nonnegative affine $L$ gives
\[
 \int Lg\dd k\le\frac b6
 \left[L_0(2g_0+g_1-ab^2/2)+L_1(g_0+2g_1-ab^2/2)\right].
\]
Include the spatial error of Section~\ref{sec:interpolation} and restore the factor. Denote the vertex upper bound, spatial error and permissible reduction by $F_{v,i},b_{T,i},D_{T,v,i}$. Use
\[
          F^+_{v,i}=F_{v,i}+\max_{T\ni v}(b_{T,i}-D_{T,v,i}).
\]
Full panels use $\int L\dd k=b(L_0+L_1)/2$ in the deduction, while transition panels use $\min(L_0,L_1)$. Round errors upward and deductions downward. Since every vertex correction suffices for each incident triangle, affine interpolation gives $F_X^+\ge F_X$.

For the pair kernel put $l=\|X-Y\|_\infty$. In a chart representing the normal perpendicular to $X-Y$, $|X-Y|=l/c$. Hence
\begin{equation}\label{eq:product}
        K_{XY}=l\big(c_i\sqrt{2cw/W}\,u_X\big)
                  \big(c_j\sqrt{2cw/W}\,u_Y\big)
\end{equation}
for $l>0$. At $l=0$ set the kernel to zero. The checker \code{linear.cpp} forms a linear lower bound for $\sqrt{2cw}$ using second derivatives. Multiply by the quartic vertex mark and a rational lower bound for $c_i/\sqrt{W_+}$. If $q_j$ are the degree-five Bernstein coefficients of the resulting lower bound, require nonnegative endpoint values $a,b$ satisfying
\[
                 (5-j)a+jb\le5q_j\quad(0\le j\le5).
\]
At a common knot take the smaller value, multiply by the smallest incident triangle scale and round down to $10^{-7}$. Take minima again for shared vertices across batches. The resulting table $\mathcal M$ gives nonnegative lower bounds on the two factors in \eqref{eq:product} by linear interpolation in slope and barycentric interpolation in position.

\section{Covering the plane}\label{sec:domain}
\subsection{The bounded mesh and the projection knots}
The sector $0\le y\le x\le R=5/4$ is divided into $16\,428$ triangles with $5\,804$ original vertices and $2\,551$ additional midpoints. Starting with rational coordinates the checker \code{mesh.py} verifies positive orientation, containment and total area $R^2/2$.

For coverage, group all oriented edges by supporting line. Include the reversed boundary of the whole sector. On each line give every start point coefficient $+1$ and every endpoint coefficient $-1$, and check that the sum at every point is zero. With a fixed direction on a line the signed covering multiplicity starts at zero and changes only by these sums. Thus oriented edges cancel on every open interval, even if one side has been subdivided. From a point off the edges take a ray transverse to all edges it meets and avoiding the vertices. The signed crossing count shows that the number of covering triangles is one in the sector interior and zero outside. The finite union of closed triangles covers the boundary by closure.

For the projection tests take every unoriented square image of the following representatives and normalize by $\eta=(a,b)/(|a|+|b|)$.
\begin{center}
\small\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$(a,b)$ & $(1,0)$ & $(1,1)$ & $(2,1)$ & $(3,1)$ & $(3,2)$ & $(5,1)$ & $(4,3)$ & $(5,2)$\\
\midrule
Subdivisions $n$ &24&32&24&16&20&12&14&14\\
Images &2&2&4&4&4&4&4&4\\
\bottomrule
\end{tabular}
\end{center}
There are 28 normals and 540 coordinates. For each edge and each segment generating a midpoint check that the open interval between the values of $n(\eta\cdot X+1/2)$ at its ends contains no integer from $0$ to $n$. The projection extrema on a triangle are attained at the endpoints of one of its edges. Thus no triangle straddles a knot in its interior. A hat is affine between consecutive knots, zero outside the target and possibly larger at a boundary than the exterior limit. Affine interpolation of the vertex values is consequently a majorant on each cell. At a generated midpoint one may use the mean of the two parent values as a majorant.

\subsection{A bound on every exterior strip}\label{sec:tail}
In $\mathcal T=\{x\ge5/4,\ 0\le y\le x\}$ use $m_X=0$, $d_X=0$ and $\rho_X=\one_{\{s_X\in I_t\}}$. These satisfy both contact tests. Any kernel with such an endpoint is zero. It remains to bound
\[
       F_i(X)=\frac{2c_i}W\int_0^\pi
        \one_{\{|s_X|\le w_Q(t)/2\}}(wh)(t,s_X)|D_i\cdot n_t|\ddt .
\]
Use 256 equal sectors for $y/x$, and fix one of them, $J=[a_0,a_1]$. The checker \code{outside.cpp} divides each slope chart into 1,000 intervals. On an interval $[u,v]$ put
\[
 \Delta=\begin{cases}
     1+\min(ua_0,ua_1),&e(k)=(1,k),\\
     \max(0,a_0-v,u-a_1),&e(k)=(-k,1).
 \end{cases}
\]
For $x\ge R_l$ we have $|X\cdot e|\ge R_l\Delta$. The panel contributes zero if $2R_l\Delta>1+\max(|u|,|v|)$. Otherwise it suffices to bound $wc^3h$ in the range
\[
 R_l\Delta\inf c\le |s_X|\le (1+\max(|u|,|v|))\sup c/2,\qquad |s_X|<1.
\]
Evenness in $s$ permits use of $|s_X|$. Take the largest interval upper bound over the relevant cells of a uniform grid of 768 intervals on $[0,1]$. Multiply by an upper bound for $(2c_i/W)(v-u)(L(u)+L(v))/2$, using convexity of $L$, and sum over the charts. The result $M_l$ bounds $F_i$ on the entire part of the sector with $x\ge R_l$.

Use 108 increasing abscissae from $R_0=1$ to $R_N=10$, given by \code{offsets} in \code{assemble.py}. For nonpositive slopes $b_l$ put
\[
 G_{J,i}(x)=\max\left(M_N,\ \max_{l<N}\{M_l+b_l(x-R_{l+1})\}\right).
\]
This function is convex and nonincreasing. On $[R_l,R_{l+1}]$ the $l$th affine function is at least $M_l$. The constant controls the last half-line. Thus $G_{J,i}$ is a majorant regardless of the shape of the actual $F_i$.

\subsection{Finite representatives for unbounded positions}
Intersect the arrangement of all projection knot lines with the three bounding lines of $\mathcal T$, including also every intersection of two knot lines in $\mathcal T$. Enumeration of the valid intersections of nonparallel lines gives 2,250 distinct vertices. Let $C$ be the closure of the relative open face containing $X$, allowing faces of dimensions zero and one. The polyhedron contains no entire line. Therefore
\[
 X=\sum_{p\in\operatorname{vert}(C)}\lambda_p p+v,\qquad
 \sum_p\lambda_p=1,\quad\lambda_p\ge0,\quad v\in\operatorname{rec}(C).
\]
Here $\operatorname{rec}(C)$ is the cone of directions along which one can remain in $C$ indefinitely, and $v_x\ge v_y\ge0$. For a direct proof, cut the face at a sufficiently large abscissa. The new vertices are obtained from old vertices by moving along unbounded edges. Using homogeneous generators $(p,1)$ for vertices and $(v_j,0)$ for rays, eliminate linear dependences until at most three independent generators remain. Choosing the first feasible system in a fixed ordering yields a measurable piecewise affine representation.

Use the same coefficients for the projection tests and the single-point bound. Outside a target interval the corresponding hat vanishes. If $\eta\cdot X$ is in the target, including either endpoint, the projection of $C$ in that direction is bounded, so $\eta\cdot v=0$ and the hats are affine on the relevant closed interval. Hence $\beta_i(X)\le\sum_p\lambda_p\beta_i(p)$.

Let $\mathcal J(p)$ contain the sectors reachable in any face incident with $p$. For an exact sector boundary use index $\min(255,\lfloor256 y/x\rfloor)$. At a vertex take $F^+_{p,i}$ to bound $\max_{J\in\mathcal J(p)}G_{J,i}(p_x)$. For the sector of $X$ we now have
\begin{equation}\label{eq:tail}
 F_i(X)\le G_{J,i}(x)\le G_{J,i}\left(\sum_p\lambda_p p_x\right)
          \le\sum_p\lambda_p F^+_{p,i}.
\end{equation}
To enclose $\mathcal J(p)$ let $q_p=n(\eta\cdot p+1/2)$ for each normal. If $q_p>0$, every incident face has $q_X\ge\min(n,\lceil q_p\rceil-1)$. If $q_p<n$, it has $q_X\le\max(0,\lfloor q_p\rfloor+1)$. In the variables $(1/x,y/x)$ these are linear constraints after multiplication by $1/x$. The file \code{wedge.py} clips the unit square by these half-planes in rational arithmetic and includes the sector indices in the resulting vertical range. Even $x\ge1$ is allowed in this relaxation.

Interpolate all vectors at this endpoint with the same weights. Since $K=0$, the residual is affine in those data at the endpoint. This reduces all pairs with an exterior endpoint to finite checks, including pairs with both endpoints outside.

\section{Certifying the two-point inequality}\label{sec:pairs}
\subsection{The remaining single-point and matrix data}
Round the upper bounds $F^+$ from Sections~\ref{sec:tables} and~\ref{sec:tail} up to multiples of $1/S$. The same final grid is used for $\Psi$ in Section~\ref{sec:psi}. The integers in \code{fill.json} divided by $10^8$ give the nonnegative vector $c$ of \eqref{eq:point}. We check its invariance under the square symmetries. At each vertex and label, division with remainder locates $\eta\cdot X$ in its interval. At most two hat functions per normal are nonzero. The integral $b_j$ is $1/(2n)$ at an endpoint and $1/n$ otherwise.

For the $339\,360$ combinations of a vertex and a label, \code{refund.py} uses nonnegative upward roundings of the projected speed and the weighted hat value, each with denominator $10^8$. The maximum numerator before subtracting $c^\top b$ is $3083226589930660095590400000000$ at denominator $10^{24}S$. Thus
\[
     F_X^++c^\top\beta(X)
        \le\frac{8016055520105057069}{3360000000000000000}
        <\frac{1193}{500}.
\]
Use the bounding interpolation on the mesh and \eqref{eq:tail} to extend this to all positions. The same file checks $c^\top b$ and every row of $\Psi u\le\omega\one$, proving \eqref{eq:point}.

At original and exterior vertices round the projection moments upward to multiples of $2^{-25}$ to obtain $\hb$. The file \code{weights.xz} specifies $\mathsf A$ with denominator $2^{32}$. It is checked to be symmetric, entrywise nonnegative and invariant under the permutations of moment coordinates. Rounded combinations of three dictionary rows specify a nonnegative vector $P_X^0$ and a real vector $V_X$ of dimension 88. These are free parameters, so there is no optimality assumption. Put
\[
           C_X=P_X^0+2^{-25}\left\lceil 2^{25}\mathsf A\hb_X\right\rceil ,
      \qquad P_X=C_X-\mathsf A\hb_X\ge0 .
\]
At a generated midpoint take the averages of the corresponding parent values of $\hb,C,V$, retaining its own $F^+$. This preserves the defining relation, nonnegativity of $P_X$ and the majorant for the moments. Apply the same affine interpolation within each cell. Square symmetries act simultaneously on the position and label, by a permutation of hats and a signed orthogonal permutation of the coordinates of $V$. The code checks compatibility with the group multiplication.

\subsection{The direction of a pair of interpolated points}\label{sec:shared}
Fix two closed triangles and a relative symmetry, already applied to the second triangle and its labels. Let their vertices be $X_i,Y_j$. Use independent indices $I,J$ with barycentric probabilities $p,q$. In this section $\E$ denotes this finite weighted average. Set
\[
 X=\E X_I,\qquad Y=\E Y_J,\qquad D_{ij}=Y_j-X_i,\qquad D=\E D_{IJ}.
\]
For fixed tangent labels $d,k$ let $N_{ij}$ be integer upper bounds on
\begin{align*}
 b_0+S\big[&F^+_{X_i}+F^+_{Y_j}+\Psi_{dk}-4
     +C_{X_i}^{\top}\hb_{Y_j}+C_{Y_j}^{\top}\hb_{X_i}
     +V_{X_i}^\top V_{Y_j}\big].
\end{align*}
The label dependence of the vectors is implicit. By affine interpolation and independence,
$S R^+_{dk}(X,Y)+b_0\le\E N_{IJ}-S K(X,Y)$.
To bound this corner residual by an integer $b$, put $R_{ij}=(N_{ij}-b)/S$. It suffices to prove
\begin{equation}\label{eq:corner}
                  \E R_{IJ}\le K(X,Y).
\end{equation}
If all nine $R_{ij}$ are nonpositive, the nonnegative kernel suffices. This also works for $D=0$.

For a displacement $(d_x,d_y)$ take coordinates $(s,t)=(d_y,-d_x)$ or $(d_x,d_y)$, allowing a simultaneous change of sign. In the respective normal charts $k=t/s$ gives the normal perpendicular to the displacement. Here $t$ is a displacement coordinate. If all the nonzero vertex displacements have $s>0$ and $l\le t/s\le r$ in one chart, their average lies in the same closed cone, with zero allowed.

Let $a_i(k),c_j(k)$ denote the angular interpolants of $\mathcal M$ at the two sets of vertices for the chosen labels. At the transformed end the normal is read through the inverse symmetry, possibly reversing slope order. The product bound \eqref{eq:product} gives
\begin{equation}\label{eq:direction}
       K(X,Y)\ge s\,\E a_I(k)\,\E c_J(k),\qquad
             k=t/s,\quad (s,t)\ \text{from }D .
\end{equation}
At $D=0$ take the right side to be zero. The common slope here is essential. The nine individual displacements may have nine different slopes.

\subsection{Extending a chart and bounding the chord error}
To accommodate displacements crossing $|k|=1$ we extend each chart to $[-2,2]$. For $x=|k|\ge1$ the first coordinate in the other chart is $xs$ and the slope there is $-1/k$. A factor in the original chart can be bounded below by $\sqrt{x}\,a(-1/k)$ from the other chart. Using this for both factors preserves \eqref{eq:direction}.

Take adjacent absolute slopes $1/2\le v<u\le1$ in the other chart, with values $A$ at $u$ and $B$ at $v$ on the appropriate signed branch. On $[1/u,1/v]$ the function $x\,a(-1/k)$ is affine. To certify a linear lower bound $L$ with nonnegative values $P,Q$ at the reciprocal endpoints, it suffices to prove
\[
              (x\,a(-1/k))^2-x L(x)^2\ge0.
\]
Homogenize to degree three in the two endpoint weights and require nonnegative coefficients. Clearing positive denominators gives
\begin{align*}
 uP^2&\le A^2,&vQ^2&\le B^2,\\
 u^2P^2+2uvPQ&\le vA^2+2uAB,&
 v^2Q^2+2uvPQ&\le uB^2+2vAB .
\end{align*}
The integer checks are in \code{atlas.hpp}. At shared knots take the smaller allowed value.

On a slope interval $[l,r]$ let
$A_i=a_i(l), B_i=a_i(r), C_j=c_j(l), D'_j=c_j(r)$.
Let $e_i$ be the maximum positive excess of the chord of $a_i$ over the piecewise linear function, or zero if there is no excess. Check the internal knots, since the difference is affine between them. Define $f_j$ similarly at the second end. For $u=(rs-t)/(r-l)$ and $v=(t-ls)/(r-l)$ we have $u,v\ge0$ and $u+v=s$. The identity
\begin{equation}\label{eq:chords}
 \frac{(uA_i+vB_i)(uC_j+vD'_j)}s
  =uA_i C_j+vB_iD'_j-\frac{uv}s(B_i-A_i)(D'_j-C_j)
\end{equation}
compares the product of chords with the chord of the products. Use $uv/s\le s/4$ and the continuous extension zero when $s=0$. Both $u$ and $v$ depend linearly on the displacement.

\subsection{A range bound for the covariance terms}\label{sec:range}
Put $L=\max_{ij}s_{ij}$ and $z=(v-u)/2$. For a linear coordinate $s$ or $z$ write $\delta_X$ for its range over $i$ at fixed $j$, which does not depend on $j$. Write $\osc$ for maximum minus minimum. Set
\begin{align*}
 M_X&=\max_i\max(A_i,B_i),&r_X&=\max_i|B_i-A_i|,\\
 s_X&=\max(\osc_i A_i,\osc_i B_i),&w_X&=\osc_i(B_i-A_i),\\
 e_X&=\max_i e_i,&h_X&=(\delta_X z)s_X/4,\\
 b_X&=L e_X+\tfrac14\big((\delta_X s)s_X+(\delta_X z)w_X\big).
\end{align*}
Use the corresponding definitions at $Y$. A sufficient condition for \eqref{eq:corner} is
\begin{equation}\label{eq:fast}
\begin{aligned}
  &\max_{ij}\left(R_{ij}-u_{ij}A_i C_j-v_{ij}B_i D'_j\right)\\
  &\quad{}+b_X M_Y+b_Y M_X+h_X r_Y+h_Y r_X+Lr_Xr_Y/4\le0 .
\end{aligned}
\end{equation}
Indeed the two lower functions in \eqref{eq:direction} are nonnegative. Replacing them by chords overestimates the product times $s$ by at most $L(e_X M_Y+e_Y M_X)$, as can be seen by first capping each function at its chord. By \eqref{eq:chords} the product of the two averaged chords contributes at most $L r_Xr_Y/4$ further error when replaced by the chord of the products.

It remains to compare $\E(u_{IJ}A_I C_J+v_{IJ}B_ID'_J)$ with $u\ov A\ov C+v\ov B\ov{D'}$. Each displacement coordinate is an additive combination of one term at each end. By independence the difference splits into covariance terms. The terms at the first end are
\[
   \cov_I\big(s_{Ij},(A_I\ov C+B_I\ov{D'})/2\big)
          +\cov_I\big(z_{Ij},B_I\ov{D'}-A_I\ov C\big).
\]
The second argument of the first covariance has range at most $s_X M_Y$. For the other covariance write the second argument as
\[
        (B_I-A_I)(\ov C+\ov{D'})/2
                 +(B_I+A_I)(\ov{D'}-\ov C)/2.
\]
Its range is at most $w_XM_Y+s_Xr_Y$. A covariance has absolute value at most one quarter of the product of the two ranges, by the variance bound and Cauchy--Schwarz. Adding the contributions at both ends gives \eqref{eq:fast}.

\subsection{A finer comparison on a slope subinterval}\label{sec:fine}
Partition $[l,r]$ into closed subintervals. On $[\alpha,\gamma]$ constrain only the actual displacement $D$ to the corresponding cone. Recompute $A_i,B_i,C_j,D'_j,e_i,f_j$ on this interval. Define the linear form
\begin{align*}
 T_{ij}(s,t)={}&\frac{\gamma s-t}{\gamma-\alpha}A_i C_j
             +\frac{t-\alpha s}{\gamma-\alpha}B_iD'_j\\
 &-s\left[e_i\max(C_j,D'_j)+f_j\max(A_i,B_i)
           +\tfrac14\big((B_i-A_i)(D'_j-C_j)\big)_+\right].
\end{align*}
By \eqref{eq:direction}, \eqref{eq:chords} and independence, $K(X,Y)\ge\E T_{IJ}(D)$. Again every term is evaluated at the same $D$. Round the two coefficients down to multiples of $1/(4\cdot2^{40})$ and subtract two additional units from the first coefficient. Since $s\ge0$ and $|t|\le2s$, the rounded form remains a lower bound even for negative $t$. Retain the notation $T_{ij}$ for it.

Apply these forms in the same linear coordinates to the differences below. Put
\begin{align*}
 C^X_j&=\max_{i<i'}\big((T_{ij}-T_{i'j})(X_{i'}-X_i)\big)_+,\\
 C^Y_i&=\max_{j<j'}\big((T_{ij}-T_{ij'})(Y_j-Y_{j'})\big)_+ .
\end{align*}
Expanding and interchanging indices gives
\begin{align*}
 \E\big[T_{IJ}(D_{IJ})-T_{IJ}(D)\big]
 ={}&\sum_j q_j\sum_{i<i'}p_i p_{i'}(T_{ij}-T_{i'j})(X_{i'}-X_i)\\
 &+\sum_i p_i\sum_{j<j'}q_jq_{j'}(T_{ij}-T_{ij'})(Y_j-Y_{j'})\\
 \le{}&\tfrac13\E(C^X_J+C^Y_I).
\end{align*}
The last inequality uses $\sum_{i<i'}p_i p_{i'}=(1-\sum_i p_i^2)/2\le1/3$, and similarly for $q$. Thus it suffices to prove $\E Z_{IJ}\le0$ for
\[
 Z_{ij}=3(R_{ij}-T_{ij}(D_{ij}))+C^X_j+C^Y_i.
\]
Take $g$ to be a positive multiple of either $t-\alpha s$ or $\gamma s-t$. If a common $\lambda\ge0$ satisfies
\begin{equation}\label{eq:mult}
             Z_{ij}+\lambda g(D_{ij})\le0
                      \qquad(1\le i,j\le3),
\end{equation}
averaging proves the claim because $g(D)\ge0$. Individual vertex displacements can lie outside this narrow cone. After clearing denominators, \code{refine.hpp} intersects the integer ranges of admissible multipliers for the nine inequalities. A proposed improvement is discarded if the intersection is empty.

\subsection{Tangent mixtures}\label{sec:mixtures}
For fixed positions and two tangent cones let $D_{ab}=S R^+_{ab}+b_0$ for their four corner pairs of labels. The goal for every pair of mixing weights is
\begin{equation}\label{eq:mixed}
        \sum_{a,b}\lambda_a\tau_bD_{ab}
              -S A_*[h(\lambda)+h(\tau)]\le E .
\end{equation}
Choose a maximizer among the four true values $D_{ab}$, breaking ties arbitrarily. The code treats each candidate centre $(d,k)$ in turn and checks the implication conditional on this corner being maximal. A centre belongs to four pairs of adjacent cones. If its certified upper bound is at most $E$, the implication follows from $h\ge0$. Otherwise let $H$ be its upper bound and $b$ an independently obtained upper bound on a different corner of the same pair of cones. Under the stated condition that corner is bounded by $\min(b,H)$. This is why different centres may use different spatial subdivisions. For each actual pair at least one implication applies. For pairs involving the exterior apply this reasoning at each vertex pair with the mixing weights fixed, and then interpolate in space. The maximizing corner need not be the same at different vertices.

To handle $h$ exactly, let $v,w$ be the two signed adjacent representatives divided by their prices and write $a=S A_*$. For each nonzero reference vector $z$ the functions
\[
    a\left(\frac{((1-t)v+tw)\cdot z}{|z|}-1\right),\qquad 0\le t\le1,
\]
are affine lower bounds for $a h(1-t,t)$. Use $z=(16-j)v+jw$ for $0\le j\le16$. The checker \code{fcoupled.py} rounds the two endpoint values down by integer comparisons after squaring, includes the zero function, and constructs the upper envelope of the minorants. At every proposed knot it evaluates all minorants, and between two consecutive knots it checks that a single minorant attains the recorded values at both ends. This verifies the piecewise linear lower bound, including the first and last knots. The procedure constructs all 32 cones in cyclic order, changing the sign of the initial vector at the wrap. It compares the computed table with \code{adjacent.inc} byte for byte.

Write a knot as $(p,q,d)$ when it gives the lower bound $d/(p+q)$ at weights $(p,q)/(p+q)$, with $p,q,d\ge0$ and $p+q>0$. Between consecutive knots at both ends the resulting upper bound in \eqref{eq:mixed} is affine in each parameter separately. Thus it suffices to check pairs of knots. Subtract $E$ from the four corner upper bounds and write the results as $W_{ab}$. At knots $(p,q,d)$ and $(u,v,f)$, the exact comparison in \code{coupled.hpp} is
\[
       u(pW_{00}+qW_{10}-d)+v(pW_{01}+qW_{11}-d)\le(p+q)f .
\]
If both parentheses are nonpositive the inequality follows from $f\ge0$.

\subsection{Subdividing the spatial domain}\label{sec:branch}
Start with a product of two closed triangles. When there is no common slope chart, or the bounds above are inconclusive, the checker may bisect a longest edge of one of the two triangles. The closed children cover their parent. Round midpoint upper estimates upward and lower mark values downward. The interpolations can also be recomputed from the current barycentric coordinates in the initial triangles. Their common denominator is $2^{12}$, so the product weights are integer multiples of $2^{-24}$. Every bisection retains both children.

The initial cost is zero. After six spatial bisections in total, maintain a separate cost for each resulting pair of cells and centre. At depth 28, or if the next midpoint exceeds the available precision, the maximum of the nine $N_{ij}$ is always a valid upper bound by $K\ge0$. Any smaller candidate must pass the full relevant test. A cost greater than $S/4$ without a proved reduction would cause failure. Costs are nonnegative, rounded upward in steps of 24, with a cap of $S/4$ only when that cap has been proved. A region inherits the maximum needed over all its descendants. Increasing a cost preserves all previously proved inequalities. The record array has a checked capacity and the computation rejects an overflow.

\subsection{Integer arithmetic}\label{sec:integer}
Projection moments, $C$ and Gram coordinates at the base vertices have units $2^{-25}$. Inner products have units $2^{-50}$. The absolute sums for the hat and constant parts of the moment vector are bounded by 72 and 32, respectively. The $C$ and Gram coordinates have absolute value at most two. Thus the two moment products and the Gram product together have absolute sum at most
$2\cdot2(72+32)+4\cdot88=768<2^{10}$.
A signed 64-bit accumulator suffices before rounding upward to the $1/S$ grid. The constant, single-point bounds and matrix entries together add less than 29 in absolute value. The initial integer entries are bounded by $800S$. Upward rounding of a midpoint average does not increase the larger integer endpoint.

In \eqref{eq:fast} the homogeneous slope coordinates $u,v$ are rounded down in units of $1/Q$ with $Q=2^{26}$. The range estimates include both endpoint errors. In integer units $u+v\le3Q$. Upper bounds for $s$ and the ranges of $s$ and $z$ are at most $3Q+2$. Mark entries are in $[0,8S]$, chord errors at most $8S+1$, endpoint ranges at most $8S$ and ranges of differences at most $16S$. Substitution into \code{screen.hpp} bounds the two error coefficients called \code{adj} and \code{extra} there by $43S$ and $13S$, respectively. The latter coefficient at the first end includes the contribution of $Lr_Xr_Y/4$.

The ARM vector path uses a signed doubling high-half multiply. With nonnegative operands shifted left seven and four bits, respectively, it gives
$\lfloor 2^{1+7+4}ab/2^{32}\rfloor=\lfloor ab/S\rfloor$.
The seven-bit shift applies to at most $8S$ and the four-bit shift to at most $43S$, including product coefficients bounded by $24S$. Both fit signed 32-bit words and the product does not saturate. Subtracted products round down. Added products receive an extra unit each. The two subtractions together are bounded by $192S$ before rounding since $u+v$ in geometric units is at most three. The four added terms are at most $896S+4$. The total absolute bound $(800+192+896)S+4$ is less than $2^{31}$. Other large products use 128-bit arithmetic as needed and ordinary signed arithmetic is compiled with overflow traps. Floating-point proposals, including proposals for multipliers, are accepted only after integer checks.

\section{The exceptional graph and the strict inequality}\label{sec:end}

\subsection{Coverage of pairs}
Move the first point into the representative sector. There are eight relative symmetries $g$ for the second point. Exchanging the ends replaces $g$ by $g^{-1}$. Six transformations are self-inverse, so for each of those we take one closed triangular half of the index square. The other two are mutual inverses. Use one of them on all ordered triangle pairs. With $N=16\,428$ the count is
\[
           6N(N+1)/2+N^2=4N^2+3N .
\]
For pairs with an exterior endpoint, place such an end first. With $a=8355$ bounded vertices and $b=2250$ exterior vertices there are $8ab$ mixed pairs. For two exterior vertices take a closed half for each self-inverse transformation and all ordered pairs for \emph{both} remaining transformations. This harmless duplication gives a total exterior count
\[
            8ab+6b(b+1)/2+2b^2=8ab+5b^2+3b .
\]
The symmetry applies to the underlying residual and price deficit, before outward rounding. The rounded estimates in reversed order need not coincide.

For each spatial pair we account for all $32^2$ possible centre labels. The following counts are from the full calculation.
\begin{center}
\small
\begin{tabular}{@{}lr@{}}
\toprule
Object & Count\\
\midrule
Bounded triangle pairs & $1\,079\,566\,020$\\
Vertex pairs involving the exterior & $175\,709\,250$\\
Initial combinations including centre labels & $1\,285\,401\,876\,480$\\
Combinations sent to refinement & $271\,328\,578$\\
Slope subintervals tested & $2\,366\,062\,958$\\
Spatial bisections & $31\,775\,406$\\
Positive records & $2\,222$\\
\bottomrule
\end{tabular}
\end{center}
For each symmetry group the number of visited refinement nodes equals the number of roots plus twice the number of bisections. The exterior cost is zero. The largest bounded cost is 360. The counts check the traversal. Coverage of the continuum follows from the interpolation bounds, closed subdivisions, cone comparisons and exterior representation above.

\subsection{A two-colour certificate}
The cost of a pair in \eqref{eq:pair} can be increased by discarding information. In every positive record retain only the two initial triangle indices and its cost. Form the graph whose edges are the resulting unordered pairs. An edge may occur more than once. Use the largest recorded cost for each edge and zero for every missing edge. This bounds the cost for any choice of the relative symmetry, the descendant cells and the two tangent mixtures. A fixed rule for the cell containing a boundary point is used at each end.

After removing isolated vertices there are 143 vertices, 268 edges and 13 connected components. Here is one colour class, in the zero-based order of \code{arrange} in \code{assemble.py},
\[
\begin{array}{rrrrrrrrrrr}
3724&3727&3736&3741&4125&4131&4381&4382&4563&4567&4595\\
4596&5081&5082&5083&5092&5093&5840&5846&6403&6406&6409\\
6487&6495&8302&8303&8374&8375&8727&9336&9338&10787&10794 .
\end{array}
\]
Colour these indices red and everything else blue, including the exterior. Every one of the $2\,222$ records has exactly one red end. The supplied \code{graph.py} reconstructs such a colouring by breadth-first search. One may also check the displayed list directly by testing membership at the two indices of each record.

For a further check, the following table groups the records by connected component, identified by the least triangle index in that component. The edge column counts each unordered pair just once. The last column gives the maximum charge in the component.
\begin{center}
\small\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
Least index & Red & Blue & Edges & Records & Maximum\\
\midrule
3724 & 2 & 2 & 4 & 29 & 96\\
3736 & 2 & 2 & 4 & 56 & 192\\
4125 & 2 & 2 & 4 & 70 & 264\\
4381 & 2 & 2 & 4 & 6 & 72\\
4563 & 2 & 2 & 4 & 4 & 48\\
4595 & 2 & 2 & 4 & 4 & 72\\
4630 & 2 & 11 & 22 & 401 & 264\\
5081 & 9 & 11 & 39 & 715 & 360\\
6140 & 3 & 47 & 129 & 646 & 120\\
7746 & 2 & 7 & 14 & 152 & 312\\
8727 & 1 & 4 & 4 & 20 & 192\\
9336 & 2 & 8 & 16 & 20 & 144\\
9995 & 2 & 10 & 20 & 99 & 168\\
\midrule
All & 33 & 110 & 268 & 2222 & 360\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Draw two independent original states with law $\sigma$ as in Section~\ref{sec:couple}. Determine the colour of each position separately, using its representative in the fundamental sector. If $p$ is the probability of red, the mean cost is at most
\[
 \iint E(X,Y)\dd\sigma_X\dd\sigma_Y
 \le360\cdot 2p(1-p)=180-720(p-\tfrac12)^2\le180 .
\]
In \eqref{eq:lower} and \eqref{eq:upper} the terms $2A_*\xi$ cancel on each list. Letting the approximation errors tend to zero gives
\[
                   0\le(180-192)/2^{20}<0 .
\]
This contradicts the assumption $L_Q\le23/10$. In particular the inequality is strict for the infimum, even if no minimizing barrier exists.
\end{proof}

\clearpage
\section{Reproducing the calculation}\label{sec:check}

\key{Files} Download the two named archives from this GitHub release.
\par\noindent{\footnotesize\sffamily\href{https://github.com/Lingyiner012/square-barrier-verification/releases/tag/unrestricted-23-v1}{https://github.com/Lingyiner012/square-barrier-verification/releases/tag/unrestricted-23-v1}\par}
\noindent\code{unrestricted-square-23-verification-v1.zip} contains the certificate data, Python and C++ source, the reference table and a file manifest.
\code{unrestricted-square-23-graph-v1.zip} contains the same table and just the final graph check. The SHA-256 digest of the complete archive is
\par\noindent{\small\ttfamily 4f046a3394c6467e4a5921dfa65813d676f43a10f826a01ff9c0c8fc9aacfcee\par}

\key{Final comparison} In either extracted directory run
\begin{center}
\code{python3 -IB graph.py}
\end{center}
The 71,116-byte file \code{primary.bin} starts with three signed little-endian 32-bit integers giving the record count, exterior cost and prefix depth. These are $2222,0,6$. Each record contains eight such integers in order, giving the relative symmetry, two initial triangle indices, two tangent labels, cost and two bisection paths. The graph test uses only the indices and costs after basic format and identity checks. It verifies the final comparison conditional on the global bounds.

\begin{samepage}
\key{Full calculation} From the root of the complete archive run
\begin{center}
\code{THREADS=7 python3 -IB -u verify.py all}
\end{center}
\end{samepage}
The reference environment is Python 3.12.10 and Apple Clang 17 on 64-bit Apple Silicon. The checker uses the Python standard library and a local C++20 compiler with 128-bit integers and signed overflow traps. It compiles code in a temporary directory and requires several GB of memory. Allow several hours. The thread count is adjustable. File checks alone are obtained by replacing \code{all} with \code{sums}. The mode \code{local} stops after the single-point estimates. Neither abbreviated check certifies all pairs.

The full run verifies the input manifest, regenerates the local bounds, checks the projection moments and parameters and recomputes all pairs. It compares sorted records including duplicates, since thread scheduling can affect their order. Finally it colours the regenerated graph and checks the positive margin $12/2^{20}$. This margin belongs to the residual inequality.

\key{Reading the implementation} The file \code{GUIDE.md} maps the estimates to the sources in \code{src}. The following entry points separate the analytic obligations from the finite calculations.
\begin{center}
\small
\begin{tabular}{@{}lp{88mm}@{}}
\toprule
Estimate & Principal files\\
\midrule
Prices and angular bounds & \code{directions.py}, \code{fields.py}, \code{energy.py}, \code{height.py}\\
Cubic comparison & \code{angle.py}, \code{taylor.py}, \code{squares.py}\\
Marks and integrals & \code{marks.cpp}, \code{linear.cpp}, \code{flux.cpp}\\
Domain and exterior & \code{mesh.py}, \code{wedge.py}, \code{outside.cpp}\\
Weights and moments & \code{refund.py}, \code{weights.py}, \code{dot.hpp}\\
Pairs and mixtures & \code{pairs.cpp}, \code{screen.hpp}, \code{refine.hpp}, \code{coupled.hpp}\\
\bottomrule
\end{tabular}
\end{center}
The counts in Section~\ref{sec:end} describe the reference run. On another platform, the preliminary screening path and the floating-point proposals can differ. The program rejects a failed inequality, a mismatch of the checked tables or a difference in the final multiset. A successful run still requires checking that the tests implement the mathematical inequalities and cover their stated domains.

\clearpage
\subsection*{Provenance and status}
The human contributor selected the problem, specified the unrestricted setting and set successive lower-bound goals. The same OpenAI Codex assistant developed the argument, performed the numerical search, wrote the verification code, conducted the computational checks and drafted the manuscript. Numerical search selected candidate data. The stated bounds depend on verification of the rounded data and on the analytic arguments above. Repeated computations can share mathematical and implementation errors. A human has checked and understood part of the proof. The work has not been peer reviewed or formalized in a proof assistant. No claim of priority is made.

\end{document}